\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\Pp}{P^{+}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\Sup}{\mathbf{S}}
\newcommand{\tn}[1]{\texttt{#1}}

\begin{document}

\title[Carmichael numbers of order three]{Carmichael numbers of order three and Agrawal's
conjecture at $r=7$, under the generalised Riemann hypothesis and a smoothness hypothesis}

\author{Vincent Mele}
\email{math@mele.law}
\thanks{E-mail: \href{mailto:math@mele.law}{math@mele.law}. ORCID: \url{https://orcid.org/0009-0003-1099-9225}.}
\date{Preprint, version of 25 December 2026; not peer reviewed. DOI: \href{https://doi.org/10.5281/zenodo.25622079}{10.5281/zenodo.25622079}}


\begin{abstract}
Howe defined a Carmichael number of order $m$ to be a composite $n$ such that $x\mapsto x^n$ is a
ring endomorphism of every $\Z/n\Z$-algebra generated as a module by $m$ elements, and gave a heuristic
argument for infinitely many of them; no Carmichael number of order three is known. We prove two conditional
results. Assume the generalised Riemann hypothesis, and assume that for some $\sigma>0$ and
$\beta\ge0$ with $\sigma<\min(\frac12-\beta,1-3\beta)$ at least $x^{1-\beta-o(1)}$ primes
$p\in(x/2,x]$ have $(p^2-1)(p^2+p+1)$ free of prime factors larger than $x^\sigma$. Then the number
of rigid Carmichael numbers of order three up to $T$ is at least $T^{1-\sigma-3\beta-o(1)}$; the same
holds at every order $m$ with $\lcm_{r\le m}(p^r-1)$ in place of $(p^2-1)(p^2+p+1)$. Under the
analogous hypothesis for primes $p\equiv 11\pmod{72}$ the same lower bound holds for squarefree $n$
with $n\equiv p\pmod{(p+1)(p^3-1)}$ at every prime $p\mid n$; these are Carmichael numbers of order
three that are not rigid, and Williams numbers. Under the hypothesis for $p^3-1$ alone and primes
$p\equiv 23\pmod{84}$ we obtain at least $T^{1-\sigma-3\beta-o(1)}$ counterexamples $n\le T$ to
Agrawal's conjecture at $r=7$, and similarly at every prime $r\equiv1\pmod 3$. No proof of the
smoothness hypothesis is known, and no example is exhibited. We also give a form of Howe's
construction under GRH alone, a range of Howe's own heuristic assumption that suffices together with GRH,
and a form with no analytic hypothesis, whose hypothesis on Howe's sets $P(3,L)$ is not known to hold
for any $L$. The main theorems and the lemmas they rest on have been stated and proved in Lean, partly by
routes other than the proofs given here. The formal proofs were accepted by the verifier of the Prove2Me
platform and also build with the standard Lean toolchain, with GRH as an explicit hypothesis.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Carmichael numbers of higher order}

Howe \cite{How} defined a \emph{Carmichael number of order $m$} to be a positive composite integer
$n$ such that the map $x\mapsto x^n$ is an endomorphism of every $\Z/n\Z$-algebra that can be
generated as a $\Z/n\Z$-module by $m$ elements (all rings are commutative with identity). For $m=1$
these are the Carmichael numbers. Howe proved the criterion quoted as Theorem~\ref{thm:howe} below:
a composite $n$ is a Carmichael number of order $m$ if and only if $n$ is squarefree and, for every
prime $p\mid n$ and every $1\le r\le m$, $n\equiv p^{i}\pmod{p^r-1}$ for some $i\ge0$. He called $n$
\emph{rigid} if moreover $n\equiv1\pmod{p^r-1}$ for all such $p$ and $r$, gave a heuristic argument,
after Erd\H{o}s, for infinitely many Carmichael numbers of every order, and found examples of
order~$2$. He wrote \cite[p.~1712]{How}: ``We would like to replace the heuristic arguments of this
paper with actual proofs, but that seems to be difficult; we have been unable to adapt the argument
of Alford, Granville, and Pomerance [3] for the infinitude of the usual Carmichael numbers to the
case of higher-order Carmichael numbers'' (his [3] is \cite{AGP} here), and \cite[p.~1715]{How}: ``examples of Carmichael
numbers of order 3 or more seem to be out of reach for the moment''. At order~$2$, Shunia
\cite[Theorem~1.1 and Corollary~1.3]{Shu} has given a lower bound $T^{c}$ for the number of
Carmichael numbers of order two up to $T$; his proof uses two recent analytic inputs, a comparison
theorem of Hughes and an extended Riemann hypothesis theorem announced by OpenAI
\cite[Section~1.4]{Shu}. We know of no Carmichael number of order three and of no theorem,
conditional or not, that asserts their existence (see Section~\ref{ss:credit} for what we searched).

\subsection{Agrawal's conjecture}

For integers $n,r\ge1$ write $\mathrm{H}(n,r)$ for the statement that $X^r-1$ divides
$(X-1)^n-(X^n-1)$ in $(\Z/n\Z)[X]$. Agrawal, Kayal and Saxena state \cite[Conjecture~6.1, p.~791]{AKS}:
``If $r$ is a prime number that does not divide $n$ and if $(X-1)^n=X^n-1\pmod{X^r-1,n}$, then
either $n$ is prime or $n^2=1\pmod r$''; they add that Lenstra and Pomerance have given a heuristic
argument suggesting that it is false \cite[p.~791]{AKS}. We call a composite $n$ prime to $r$ with
$\mathrm{H}(n,r)$ and $n^2\not\equiv1\pmod r$ a \emph{counterexample to Agrawal's conjecture at $r$}.
Shunia \cite[Theorem~1.5]{Shu}, with the analytic inputs mentioned above, gives counterexamples
with $n^2\equiv-1\pmod r$ at every prime $r$ of a fixed finite set of primes $r\equiv1\pmod4$, and
at $r=5$; his Theorem~1.6 gives pairs $(n,r)$ with $r>(\log_2n)^A$ and $n^2\equiv-1\pmod r$. A congruence $n^2\equiv-1\pmod r$ forces $r\equiv1\pmod4$ for odd $r$, so primes
$r\equiv3\pmod 4$ such as $r=7$ are not reached that way; at $r=7$ a counterexample must have
$n\bmod 7$ of order $3$ or $6$ in $(\Z/7\Z)^\times$. We know of no counterexample at $r=7$, and of no
theorem asserting one.

\subsection{The hypothesis}

All our main results assume the generalised Riemann hypothesis and a hypothesis of the following
shape. Here $\Pp(k)$ is the largest prime factor of $k\ge2$, and $\Pp(1)=1$.

\begin{definition}[Smooth supply]\label{def:supply}
Let $\cC$ be a set of primes, $F$ a function from the positive integers to the natural numbers,
and $\sigma,\beta$ real numbers. We say that $\Sup(\cC,F;\sigma,\beta)$ holds if for every $\eps>0$
there is $x_0$ such that for every real $x\ge x_0$ at least $x^{1-\beta-\eps}$ primes $p\in\cC$ with
$x/2<p\le x$ have every prime factor of $F(p)$ at most $x^{\sigma}$, that is, $\Pp(F(p))\le x^\sigma$.
In all our uses $F(p)\ge1$ for $p\ge3$.
We call $(\sigma,\beta)$ \emph{admissible} if $\sigma>0$, $\beta\ge0$, $\sigma<\frac12-\beta$ and
$\sigma<1-3\beta$.
\end{definition}

Admissibility forces $\beta<\frac13$; for $\beta\le\frac14$ the binding condition is
$\sigma<\frac12-\beta$. The functions $F$ that occur are $p^3-1=(p-1)(p^2+p+1)$,
$(p+1)(p^3-1)=(p^2-1)(p^2+p+1)$ and, at order $m$,
\begin{equation}\label{eq:Nm}
N^{(m)}_p:=\lcm_{1\le r\le m}(p^r-1),
\end{equation}
so that $N^{(3)}_p=(p+1)(p^3-1)$ (Proposition~\ref{prop:local}). Each of them contains the quadratic
factor $p^2+p+1$ as soon as $m\ge3$, and admissibility requires its prime factors to be smaller than
$x^{1/2}$, that is, smaller than about the fourth root of $p^2+p+1$. We do not know a proof of any
of the hypotheses $\Sup$ used below for any admissible pair (Section~\ref{sec:hyp}).

GRH is the statement that $L(s,\chi)\ne0$ for every Dirichlet character $\chi$ and every complex $s$
with $\re s>\frac12$, the point $s=1$ being excepted when $\chi$ is principal.

Proofs of GRH for Dirichlet $L$-functions formalised in the Lean proof assistant were announced in
November 2026 by Alp\"oge \cite{Alp} and in December 2026 by OpenAI (see \cite[ref.~18]{Shu}). Shunia
\cite[Section~1.4]{Shu} uses the latter as a theorem. These proofs have not been refereed. We keep GRH as an
explicit hypothesis throughout. GRH is used only through Lemmas~\ref{lem:grh}--\ref{lem:gap}, and the formal proofs of
Section~\ref{sec:formal} do not use any formal proof of GRH.

\subsection{Results}

\begin{theorem}[Rigid Carmichael numbers]\label{thm:rigid}
Assume GRH, let $(\sigma,\beta)$ be admissible and let $\eps>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $m\ge1$, and assume $\Sup(\text{all primes},N^{(m)};\sigma,\beta)$. Then for all large $T$
the number of rigid Carmichael numbers $n\le T$ of order $m$ is at least $T^{1-\sigma-3\beta-\eps}$.
\item Assume $\Sup(\text{all primes},(p+1)(p^3-1);\sigma,\beta)$. Then for all large $T$ the number
of rigid Carmichael numbers $n\le T$ of order $3$ is at least $T^{1-\sigma-3\beta-\eps}$.
\end{enumerate}
\end{theorem}

We say that $n$ is \emph{of Frobenius type} if $n$ is squarefree and composite and
$n\equiv p\pmod{(p+1)(p^3-1)}$ for every prime $p\mid n$. A \emph{Williams number} is an odd
squarefree composite $n$ with $p-1\mid n-1$ and $p+1\mid n+1$ for every prime $p\mid n$ (the name is
McIntosh and Dipra's \cite[Section~1]{MD}, after Echi's ``$1$-Williams numbers''; see also
\cite[Section~1]{Shu}). Williams \cite{Wil} asked whether a Carmichael number can satisfy a universal
Lucas congruence for a discriminant of Jacobi symbol $-1$, and showed that such a number has these
divisibilities; Shunia \cite[Theorem~1.1 and Corollary~1.2]{Shu}, with the analytic inputs mentioned
above, gives at least $T^{c}$ Williams numbers up to $T$ and answers that question.

\begin{theorem}[Numbers of Frobenius type]\label{thm:frob}
Assume GRH, let $(\sigma,\beta)$ be admissible and assume
$\Sup(\{p\equiv11\ (\mathrm{mod}\ 72)\},(p+1)(p^3-1);\sigma,\beta)$. Then for every $\eps>0$ and
all large $T$ at least $T^{1-\sigma-3\beta-\eps}$ integers $n\le T$ are of Frobenius type. Each of
them is a Carmichael number of order three, is not rigid, and is a Williams number.
\end{theorem}

\begin{theorem}[Agrawal's conjecture at a prime $r\equiv1\pmod 3$]\label{thm:agr}
Let $r$ be a prime and $c$ an integer with $0\le c<r$, $c^3\equiv1\pmod r$ and $c\ne1$. Assume
GRH, let $(\sigma,\beta)$ be admissible and assume
$\Sup(\{p\equiv11\ (\mathrm{mod}\ 12),\ p\equiv c\ (\mathrm{mod}\ r)\},p^3-1;\sigma,\beta)$. Then for
every $\eps>0$ and all large $T$ at least $T^{1-\sigma-3\beta-\eps}$ integers $n\le T$ are
squarefree, have every prime factor $\equiv c\pmod r$, satisfy $n\equiv c\pmod r$, and are
counterexamples to Agrawal's conjecture at $r$.
\end{theorem}

Such a $c$ exists exactly when $r\equiv1\pmod3$; then $c^2\not\equiv1\pmod r$
(Proposition~\ref{prop:cubic}). For $r=7$ and $c=2$ the class $p\equiv 11\pmod{12}$, $p\equiv
2\pmod 7$ is $p\equiv 23\pmod{84}$:

\begin{corollary}[$r=7$]\label{cor:seven}
Assume GRH, let $(\sigma,\beta)$ be admissible and assume
$\Sup(\{p\equiv23\ (\mathrm{mod}\ 84)\},p^3-1;\sigma,\beta)$. Then for every $\eps>0$ and all large
$T$ at least $T^{1-\sigma-3\beta-\eps}$ integers $n\le T$ are squarefree, have every prime factor
$\equiv2\pmod7$, satisfy $n\equiv2\pmod7$, and are counterexamples to Agrawal's conjecture at $r=7$.
\end{corollary}

One residue class gives the three properties at once:

\begin{theorem}\label{thm:443}
Assume GRH, let $(\sigma,\beta)$ be admissible and assume
$\Sup(\{p\equiv443\ (\mathrm{mod}\ 504)\},(p+1)(p^3-1);\sigma,\beta)$. Then for every $\eps>0$ and
all large $T$ at least $T^{1-\sigma-3\beta-\eps}$ integers $n\le T$ are of Frobenius type, have every
prime factor $\equiv2\pmod 7$, satisfy $n\equiv2\pmod7$, and are counterexamples to Agrawal's
conjecture at $r=7$; each of them is also a non-rigid Carmichael number of order three and a
Williams number.
\end{theorem}

Since $443\equiv11\pmod{72}$ and $443\equiv23\pmod{84}$, the hypothesis of Theorem~\ref{thm:443}
implies those of Theorem~\ref{thm:frob} and Corollary~\ref{cor:seven}; we do not know whether the
hypothesis of Theorem~\ref{thm:rigid}(b) or of Theorem~\ref{thm:frob} implies that of
Corollary~\ref{cor:seven}, because these hypotheses concern different residue classes.

Three further statements need less, or other, input. Proposition~\ref{prop:G} is a form of Howe's
construction under GRH alone: a set of $N$ primes $p\in(x/2,x]$ with $p\nmid L$ and $p^r-1\mid L$
for $r\le m$ yields a rigid Carmichael number of order $m$ as soon as $x$ is large,
$N\ge x^{1/2+\eta}\log(Lx)$ and $N^3\ge x^{2+\eta}\log L$. Corollary~\ref{cor:assumption} shows that GRH and Howe's own heuristic
assumption \cite[p.~1714]{How}, in a range of its exponents, give infinitely many rigid Carmichael
numbers of order three. Theorem~\ref{thm:dav} needs no analytic hypothesis: if Howe's set $P(3,L)$
(the primes $p\nmid L$ with $p^r-1\mid L$ for $r\le3$) has more than $2\lambda(L)(1+\log\varphi(L))$ elements for infinitely many $L$, where $\lambda(L)$
is the exponent of $(\Z/L\Z)^\times$, there are infinitely many rigid Carmichael numbers of order
three.

\subsection{What is proved, and what is not}

\begin{enumerate}[label=(\roman*)]
\item Every main result is an implication. Its hypotheses are GRH and a smoothness hypothesis
$\Sup$ for which no proof is known. Theorems~\ref{thm:rigid}--\ref{thm:443} do not show that any
Carmichael number of order three, any integer of Frobenius type, or any counterexample to Agrawal's
conjecture at $r=7$ exists. We exhibit none, and we made no computer search for them.
\item The hypotheses $\Sup$ cannot be confirmed by computation: they are asymptotic, with an
unspecified $x_0(\eps)$.
\item What the hypotheses require is smoothness of $p^2+p+1$ at prime arguments, jointly with $p-1$
(and, for Theorems~\ref{thm:rigid}(b), \ref{thm:frob} and~\ref{thm:443}, with $p+1$), with all prime
factors below $x^{\sigma}$, $\sigma<\frac12$, for a set of primes of size $x^{1-\beta-o(1)}$. The
upper limit $\frac12$ comes from GRH: in the proofs the error term of the prime number theorem for
characters modulo a modulus $M$ with $\log M\approx x^{\sigma}$ is about $x^{1/2}\log M$ and must be
smaller than the number $x^{1-\beta}$ of primes used (Lemma~\ref{lem:gap}). The condition
$\sigma<1-3\beta$ comes from the size of the subsets in the counting step (Lemma~\ref{lem:subset}).
\item Heuristically, if the factors $p-1$, $p+1$ and $p^2+p+1$ of a prime $p\approx x$ behaved like
independent integers of their sizes, the proportion of primes with $(p+1)(p^3-1)$ free of prime
factors larger than $x^\sigma$ would be about $\rho(1/\sigma)^2\rho(2/\sigma)$, where $\rho$ is
Dickman's function, a positive constant for each fixed $\sigma>0$. This would give every hypothesis
$\Sup$ of this paper with $\beta=0$ and every $\sigma>0$, and then exponents arbitrarily close to $1$.
This is a heuristic, not a statement about what is known; see Section~\ref{sec:hyp}.
\end{enumerate}

\subsection{What is due to whom}\label{ss:credit}

The notion of a Carmichael number of order $m$, the criterion (Theorem~\ref{thm:howe}), rigid
numbers, the sets $P(m,L)$, $C(m,L)$ and the construction (Lemma~\ref{lem:howecon}) and the
heuristic are Howe's \cite{How}. The design of the proofs of Theorems~\ref{thm:frob}--\ref{thm:443}
is Shunia's order-two construction \cite[Theorem~14.2]{Shu} carried to order three: a colouring that
makes the congruences $g\equiv p\pmod{F(p)}$ compatible, a root prime $p_0\equiv g$ modulo the
least common multiple of the $F(p)$, the removal of the primes dividing $F(p_0)$, and a set of primes
on which no character of the group they generate is close to $1$. His Theorem~14.2 asserts one such
integer for arbitrarily large $x$; the statements here are counts for all large $T$, obtained with the
random subsets of Lemma~\ref{lem:subset}. Our Lemma~\ref{lem:prime} is his
Corollary~2.2 \cite{Shu} with the exponent and the uniformity in the modulus made explicit, and our
Lemma~\ref{lem:gap} is the part of his Proposition~4.1 \cite{Shu} with $A=1$ that we use, written for
sets of $x^{1-\beta-o(1)}$ primes; we prove both from GRH. Building Carmichael numbers as products of
primes from a large pool, whose product is $1$ modulo a common modulus, goes back to Erd\H{o}s (as Howe
recalls \cite[Section~3]{How}) and to Alford, Granville and Pomerance \cite{AGP}; the Davenport-constant
bound of Lemma~\ref{lem:dav} is a weak form of \cite[Theorem~1.1]{AGP}, as in \cite[Lemma~3]{BP}. The
bound of
Lemma~\ref{lem:grh} for sums over primes under GRH is classical; Shunia's Lemma~2.1 \cite{Shu} is a
bound of the same form for non-principal characters, and we include a proof because the uniformity in
the modulus matters.

What we have not found in the literature, and believe to be new, is: the local condition at order
three in the form of Proposition~\ref{prop:local}; Theorems~\ref{thm:rigid}--\ref{thm:443} and
Corollary~\ref{cor:seven}; Proposition~\ref{prop:G}; Corollary~\ref{cor:assumption}; and
Theorem~\ref{thm:dav}. The search behind this sentence was limited: generic web searches for
conditional or unconditional existence results for Carmichael numbers of order at least three and
for smooth values of $p^2+p+1$ at primes, the papers citing \cite{How} that a citation index lists,
and the preprints on Carmichael numbers and Agrawal's conjecture posted in December 2026 that we
know of. It is not a systematic review of the literature.

\subsection{Formal verification, and the plan of the paper}

The theorems of this paper, and the lemmas they rest on, have been stated and proved in Lean~4 with
Mathlib, and the proofs have been accepted by the verifier of the Prove2Me platform; they also compile with
the standard Lean toolchain, with GRH as an
explicit hypothesis (Section~\ref{sec:formal}). Section~\ref{sec:howe} treats Howe's criterion and
the local condition at order three, Section~\ref{sec:agr} Agrawal's congruence,
Section~\ref{sec:grh} the consequences of GRH, Section~\ref{sec:subset} subset products,
Section~\ref{sec:colour} the compatible subfamilies, and Section~\ref{sec:counts} the counts and the
proofs of Theorems~\ref{thm:rigid}--\ref{thm:443}. Section~\ref{sec:G} gives Howe's construction under
GRH and the range of his assumption, Section~\ref{sec:dav} the form without GRH, and
Section~\ref{sec:hyp} remarks on the hypotheses.

\subsection*{Notation}
The letters $p$, $q$, $\ell$ denote primes. $\omega(k)$ is the number of distinct prime factors of
$k$, $\varphi$ is Euler's function, and $\log$ is the natural logarithm. For a finite set $B$ of
integers, $\prod B$ is the product of its elements ($\prod\emptyset=1$). For a complex number $z$
with $|z|=1$ we write $\nm{z}:=|\arg z|/(2\pi)$ with $\arg z\in(-\pi,\pi]$; if $z=\ee^{2\pi it}$, then
$\nm z$ is the distance from $t$ to the nearest integer, so $\nm{zw}\le\nm z+\nm w$ and
$\nm{z^k}\le k\nm z$. For a subgroup $D$ of $(\Z/M\Z)^\times$, a \emph{character} of $D$ is a
homomorphism $\psi:D\to\C^\times$, and for an integer $a$ prime to $M$ with $a\bmod M\in D$ we
write $\psi(a)$ for $\psi(a\bmod M)$. ``For all large $x$'' means ``for all $x\ge x_0$'', where $x_0$
may depend on every quantity fixed before $x$.

\section{Howe's criterion and the local condition at order three}\label{sec:howe}

\begin{theorem}[Howe {\cite[Theorem~1]{How}}]\label{thm:howe}
``Let $m$ and $n$ be positive integers with $n$ composite. Then $n$ is a Carmichael number of order
$m$ if and only if the following two conditions hold: (i) $n$ is squarefree; (ii) for every prime
divisor $p$ of $n$ and for every integer $r$ with $1\le r\le m$, there is an integer $i\ge0$ such
that $n\equiv p^i \bmod (p^r-1)$.''
\end{theorem}

We use Howe's proof as published. For a prime $p$ we write $\mathrm{L}_m(p,n)$ for condition (ii) at
$p$: for every $1\le r\le m$ there is $i\ge0$ with $n\equiv p^i\pmod{p^r-1}$. Following Howe
\cite[Section~3]{How}, for integers $m,L\ge1$ let $P(m,L)$ be the set of primes $p\nmid L$ with
$p^r-1\mid L$ for every $1\le r\le m$, and $C(m,L)$ the set of squarefree integers $n>1$ with
$n\equiv1\pmod L$ all of whose prime factors lie in $P(m,L)$.

\begin{lemma}[Howe's construction]\label{lem:howecon}
Let $m,L\ge1$. Every element of $C(m,L)$ that is not prime is a rigid Carmichael number of order $m$.
\end{lemma}

\begin{proof}
Let $n\in C(m,L)$ be composite, $p\mid n$ and $1\le r\le m$. Then $p^r-1\mid L\mid n-1$, so
$n\equiv 1=p^0\pmod{p^r-1}$. As $n$ is squarefree, Theorem~\ref{thm:howe} shows that $n$ is a
Carmichael number of order $m$, and the congruences $n\equiv1\pmod{p^r-1}$ make it rigid.
\end{proof}

This is Howe's argument \cite[p.~1714]{How}. The hypothesis that $n$ is not prime is needed only for
$m=1$: for instance $3\in C(1,2)$. For $m\ge2$ an element of $C(m,L)$ cannot be prime, since $p\equiv
1\pmod L$ and $p^2-1\mid L$ would give $p^2-1\le p-1$.

\begin{proposition}[The local condition at order three]\label{prop:local}
Let $p$ be a prime and $N_p:=(p+1)(p^3-1)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\lcm(p-1,p^2-1,p^3-1)=N_p$; in particular $N^{(3)}_p=N_p$.
\item For every integer $n\ge0$, $\mathrm{L}_3(p,n)$ holds if and only if there are $a\in\{0,1\}$ and
$b\in\{0,1,2\}$ with $n\equiv p^a\pmod{p^2-1}$ and $n\equiv p^b\pmod{p^3-1}$.
\item Exactly $6$ integers $0\le x<N_p$ satisfy $\mathrm{L}_3(p,x)$.
\item A natural number $t$ satisfies ``$\mathrm{L}_3(p,x+t)\Leftrightarrow\mathrm{L}_3(p,x)$ for
every natural number $x$'' if and only if $N_p\mid t$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $p-1$ divides $p^2-1$, and $\gcd(p^2-1,p^3-1)=p^{\gcd(2,3)}-1=p-1$. Hence
$\lcm(p^2-1,p^3-1)=(p^2-1)(p^3-1)/(p-1)=N_p$.

(b) Since $p^2\equiv1\pmod{p^2-1}$, the powers of $p$ modulo $p^2-1$ are $1$ and $p$; since
$p^3\equiv1\pmod{p^3-1}$, those modulo $p^3-1$ are $1,p,p^2$. So the conditions at $r=2$ and $r=3$
are the two congruences of (b). The condition at $r=1$ is $n\equiv1\pmod{p-1}$, and it follows from
the condition at $r=2$, because $p-1\mid p^2-1$ and $p^a\equiv1\pmod{p-1}$.

(c) The two moduli have greatest common divisor $p-1$, and $p^a\equiv1\equiv p^b\pmod{p-1}$. By the
Chinese remainder theorem for moduli that are not coprime, each pair $(a,b)$ determines exactly one
class modulo $\lcm(p^2-1,p^3-1)=N_p$. Different $a$ give different classes modulo $p^2-1$, because
$1<p<p^2-1$, and different $b$ give different classes modulo $p^3-1$, because
$1<p<p^2<p^3-1$. So the six classes are distinct, and by (b) they are all the solutions.

(d) If $N_p\mid t$ the condition holds, since $\mathrm{L}_3(p,x)$ depends only on $x\bmod N_p$ by (b)
and (a). Conversely, let $\cC_p\subseteq\Z/N_p\Z$ be the set of the six classes, and suppose
$\cC_p+t=\cC_p$. Let $r\in\{2,3\}$, $q:=p^r-1$, and let $A_r$ be the image of $\cC_p$ in $\Z/q\Z$;
since every pair $(a,b)$ occurs, $A_2=\{1,p\}$ and $A_3=\{1,p,p^2\}$, of $r$ elements, and $A_r+t=A_r$.
Then $A_r$ is a union of cosets of the subgroup $H$ of $\Z/q\Z$ generated by $t$, so $|H|$ divides
both $q$ and $r$. Suppose $|H|>1$, so that $|H|=r$ and $A_r$ is a single coset of $H$. Then every
difference of two elements of $A_r$ lies in $H=\{0,q/r,\dots,(r-1)q/r\}$; in particular $p-1$ is
congruent to a non-zero multiple of $q/r$. But $0<p-1<q/r$: for $r=2$ because $q/2=(p-1)(p+1)/2$,
and for $r=3$ because $q/3=(p-1)(p^2+p+1)/3$. This is impossible, so $|H|=1$, that is, $q\mid t$. So
$p^2-1$ and $p^3-1$ divide $t$, and so does their least common multiple $N_p$.
\end{proof}

The rigid class is $(a,b)=(0,0)$, and $(a,b)=(1,1)$ is $n\equiv p\pmod{N_p}$, the condition defining
integers of Frobenius type. Part (d) says that there is no modulus smaller than $N_p$ that controls
the local condition at $p$: whatever class is chosen, all of $p-1$, $p+1$ and $p^2+p+1$ enter.

\begin{lemma}\label{lem:frobprop}
Every integer of Frobenius type is a Carmichael number of order three, is not a rigid Carmichael
number of order three, and is a Williams number.
\end{lemma}

\begin{proof}
Let $n$ be of Frobenius type and $p\mid n$. For $r=1,2,3$, $p^r-1$ divides $N_p$, so
$n\equiv p\pmod{p^r-1}$: condition (ii) of Theorem~\ref{thm:howe} holds with $i=1$, and $n$ is
squarefree and composite, so $n$ is a Carmichael number of order three. It is not rigid, since a
rigid $n$ would have $p\equiv n\equiv1\pmod{p^2-1}$, which is impossible as $0<p-1<p^2-1$. Being
squarefree and composite, $n$ has an odd prime factor $q$, and $N_q$ is even, so $n\equiv q\pmod 2$
is odd. Finally $p-1$ and $p+1$ divide $N_p$, so $n\equiv p\equiv1\pmod{p-1}$ and
$n\equiv p\equiv-1\pmod{p+1}$.
\end{proof}

\section{Agrawal's congruence}\label{sec:agr}

\begin{lemma}\label{lem:frobcong}
Let $n\ge1$ be squarefree, $r\ge1$ with $\gcd(n,r)=1$, and $f\ge0$, and suppose that every prime
$p\mid n$ satisfies $r\mid p^f-1$ and $p^f-1\mid n-p$. Then for every integer $a$, $X^r-1$ divides
$(X+a)^n-(X^n+a)$ in $(\Z/n\Z)[X]$.
\end{lemma}

\begin{proof}
Put $G:=(X+a)^n-(X^n+a)$. Since $X^r-1$ is monic, division with remainder by it is defined over every
commutative ring and commutes with reduction modulo a prime $p\mid n$. As $n$ is squarefree, an
element of $\Z/n\Z$ vanishes when it vanishes modulo every $p\mid n$. So it suffices to show that
$X^r-1$ divides $G$ in $\F_p[X]$ for every prime $p\mid n$ (for $n=1$ there is nothing to prove).

Let $p\mid n$. If $f=0$, then $0\mid n-p$ gives $n=p$, and $G=(X+a)^p-X^p-a=0$ in $\F_p[X]$. Let
$f\ge1$. Since $p\nmid r$, the polynomial $X^r-1$ is separable over $\F_p$, and since $r\mid p^f-1$,
all its roots lie in $\F_{p^f}$. Write $n=p+k(p^f-1)$ with $k\ge0$. Every $y\in\F_{p^f}$ satisfies
$y^n=y^p$: for $y\ne0$ because $y^{p^f-1}=1$, and for $y=0$ trivially. For a root $\zeta$ of
$X^r-1$ we get $(\zeta+a)^n=(\zeta+a)^p=\zeta^p+a$ and $\zeta^n+a=\zeta^p+a$, so $G(\zeta)=0$. Hence
the separable polynomial $X^r-1$ divides $G$ in $\F_{p^f}[X]$, and therefore in $\F_p[X]$.
\end{proof}

\begin{proposition}\label{prop:cubic}
Let $r$ be a prime and $c$ an integer with $0\le c<r$, $c^3\equiv1\pmod r$ and $c\ne1$. Let $n$ be
squarefree and composite, and suppose that every prime $p\mid n$ satisfies $p\equiv c\pmod r$ and
$p^3-1\mid n-p$. Then $n\equiv c\pmod r$, and $n$ is a counterexample to Agrawal's conjecture at $r$.
\end{proposition}

\begin{proof}
Since $0^3\not\equiv1$, $c\ne0$, so no prime factor of $n$ equals $r$ and $\gcd(n,r)=1$. Every
$p\mid n$ has $p^3\equiv c^3\equiv1\pmod r$, so Lemma~\ref{lem:frobcong} applies with $f=3$; with
$a=-1$ it gives $\mathrm{H}(n,r)$. For any prime $p\mid n$ we have $n\equiv p\pmod{p^3-1}$ and
$r\mid p^3-1$, so $n\equiv p\equiv c\pmod r$. If $n^2\equiv1\pmod r$, then $c^2\equiv1$, and with
$c^3\equiv1$ this gives $c\equiv1\pmod r$, so $c=1$, which is excluded. So $n^2\not\equiv1\pmod r$.
\end{proof}

The hypotheses force $c$ to have order $3$ in $(\Z/r\Z)^\times$, hence $r\equiv1\pmod 3$. For
$r=7$, $c\in\{2,4\}$.

\section{Sums over primes under GRH}\label{sec:grh}

For a smooth function $u$ with compact support in $(0,\infty)$ put
$\hat u(s)=\int_0^\infty u(v)v^{s-1}\,dv$, an entire function; three integrations by parts give
\begin{equation}\label{eq:mellin}
|\hat u(s)|\le C'_u(1+|s|)^{-3}\qquad(\tfrac12\le\re s\le2).
\end{equation}

\begin{lemma}\label{lem:grh}
Assume GRH. Let $u$ be a smooth function with compact support in $(0,\infty)$. There is a constant
$C_u$ such that for every Dirichlet character $\chi$ modulo $q\ge1$ and every $Y\ge\ee^4$,
\[
\Bigl|\sum_p u(p/Y)(\log p)\chi(p)-\delta_\chi\,\hat u(1)\,Y\Bigr|\le C_u\sqrt Y(\log Y)^2\log(3q),
\]
where $\delta_\chi=1$ if $\chi$ is principal and $\delta_\chi=0$ otherwise.
\end{lemma}

\begin{proof}
\emph{Step 1: logarithmic derivatives.} We use the Borel--Carath\'eodory theorem \cite{Tit} in the
following form: if $f$ is analytic in the disc $|z-z_0|<R$, $f(z_0)=0$ and $\re f\le A$ there, then
\begin{equation}\label{eq:BC}
|f'(z)|\le\frac{8AR}{(R-|z-z_0|)^2}\qquad(|z-z_0|<R).
\end{equation}
Indeed, with $\varrho=|z-z_0|$, every $w$ with $|w-z|=(R-\varrho)/2$ has $|w-z_0|\le(R+\varrho)/2$,
so the theorem gives $|f(w)|\le2A\frac{(R+\varrho)/2}{(R-\varrho)/2}\le\frac{4AR}{R-\varrho}$, and
Cauchy's estimate on the circle $|w-z|=(R-\varrho)/2$ gives \eqref{eq:BC}.

Let $\chi$ be non-principal modulo $q$, $\tau\in\R$, $z_0=2+i\tau$ and $R=\frac32$. Partial summation
and $|\sum_{n\le t}\chi(n)|\le q$ give $|L(z,\chi)|\le q|z|/\re z$ for $\re z>0$. By GRH,
$L(z,\chi)\ne0$ for $\re z>\frac12$ (if $\chi$ is induced by a primitive $\chi^*$, the two
$L$-functions differ by finitely many factors $1-\chi^*(p)p^{-z}$, which vanish only on $\re z=0$).
So $f(z)=\log L(z,\chi)-\log L(z_0,\chi)$ is analytic in $|z-z_0|<\frac32$. There $|z|\le\frac72+|\tau|$
and $\re z>\frac12$, and $|L(z_0,\chi)|^{-1}\le\zeta(2)$, so
\[
\re f(z)\le\log\bigl(2q(\tfrac72+|\tau|)\bigr)+\log\zeta(2)\le3\log\bigl(q(3+|\tau|)\bigr)=:A.
\]
For $s=\sigma_0+i\tau$ with $\frac12+\frac1{\log Y}\le\sigma_0\le2$ we have $R-|s-z_0|=\sigma_0-\frac12\ge
1/\log Y$, and \eqref{eq:BC} gives
\begin{equation}\label{eq:logder}
\Bigl|\frac{L'}L(\sigma_0+i\tau,\chi)\Bigr|\le36(\log Y)^2\log\bigl(q(3+|\tau|)\bigr).
\end{equation}
For the zeta function put $g(z)=(z-1)\zeta(z)$, entire, with $g(1)=1$ and, by GRH, no zeros in
$\re z>\frac12$. From $\zeta(z)=\frac z{z-1}-z\int_1^\infty\{t\}t^{-z-1}\,dt$ ($\re z>0$) we get
$|g(z)|\le|z|+|z||z-1|/\re z\le4(3+|\tau|)^2$ in the disc, and $|g(z_0)|\ge|\zeta(2+i\tau)|\ge\zeta(2)^{-1}$.
The same argument with $f=\log g-\log g(z_0)$ and $A=4\log(3+|\tau|)$ gives
\begin{equation}\label{eq:logderzeta}
\Bigl|\frac{\zeta'}\zeta(\sigma_0+i\tau)+\frac1{\sigma_0+i\tau-1}\Bigr|\le48(\log Y)^2\log(3+|\tau|).
\end{equation}
If $\chi_0$ is principal modulo $q$, then $\frac{L'}L(s,\chi_0)=\frac{\zeta'}\zeta(s)+\sum_{p\mid q}
\frac{\log p}{p^s-1}$, and the sum is at most $\sum_{p\mid q}\frac{\log p}{\sqrt p-1}\le\frac52\log q$ in
absolute value for $\re s\ge\frac12$.

\emph{Step 2: the contour.} With the von Mangoldt function $\Lambda$, Mellin inversion gives
\[
\sum_{n\ge1}\Lambda(n)\chi(n)u(n/Y)=\frac1{2\pi i}\int_{\re s=2}-\frac{L'}L(s,\chi)\,\hat u(s)\,Y^s\,ds.
\]
We move the line of integration to $\re s=\sigma_1:=\frac12+\frac1{\log Y}\le\frac34$; by
\eqref{eq:mellin}, \eqref{eq:logder} and \eqref{eq:logderzeta} the integrand tends to $0$ on
horizontal segments. If $\chi$ is non-principal there is no pole, and since $Y^{\sigma_1}=\ee\sqrt Y$
the new integral is at most
\[
\frac{\ee\sqrt Y}{2\pi}\,36(\log Y)^2C'_u\int_{-\infty}^\infty\frac{\log q+\log(3+|t|)}{(1+|t|)^3}\,dt\ \ll_u\
\sqrt Y(\log Y)^2\log(3q).
\]
If $\chi=\chi_0$, the simple pole of $-\frac{L'}L(s,\chi_0)$ at $s=1$, with residue $1$, contributes
$\hat u(1)Y$, and on the new line, where $|s-1|\ge\frac14$,
$|\frac{L'}L(s,\chi_0)|\le4+48(\log Y)^2\log(3+|t|)+\frac52\log q$; the integral is bounded as before.

\emph{Step 3: prime powers.} The terms $n=p^j$ with $j\ge2$ contribute at most
$\max|u|\sum_{p^j\le c_uY,\,j\ge2}\log p\ll_u\sqrt Y$, where the support of $u$ lies in $(0,c_u]$.
\end{proof}

\begin{lemma}[A prime in a residue class]\label{lem:prime}
Assume GRH. There is $Z_0$ such that for every integer $L\ge2$, every integer $g$ prime to $L$ and
every real $Z\ge Z_0$ there is a prime $p_0\equiv g\pmod L$ with $(LZ)^6/2<p_0<(LZ)^6$.
\end{lemma}

\begin{proof}
Fix a smooth $v\ge0$, not identically $0$, with compact support in $(\frac12,1)$, and let $C_v$ be the
constant of Lemma~\ref{lem:grh}. Let $Z\ge1$ and $x:=(LZ)^6$, so that $L\le x^{1/6}$ and $x\ge 64$.
By orthogonality of the characters modulo $L$ (which vanish at the primes dividing $L$),
\[
\sum_{p\equiv g\,(L)}v(p/x)\log p=\frac1{\varphi(L)}\sum_{\chi\bmod L}\overline\chi(g)\sum_pv(p/x)(\log
p)\chi(p).
\]
By Lemma~\ref{lem:grh}, if $x\ge\ee^4$, the principal character contributes at least
$\hat v(1)x-C_v\sqrt x(\log x)^2\log(3L)$ to the inner sums, and each of the other $\varphi(L)-1$
characters at most $C_v\sqrt x(\log x)^2\log(3L)$ in absolute value. As $\varphi(L)\le L\le x^{1/6}$
and $\log(3L)\le2\log x$, the left-hand side is at least
$\varphi(L)^{-1}\bigl(\hat v(1)x-2C_vx^{2/3}(\log x)^3\bigr)$, which is positive once $x$ exceeds a
bound depending on $v$ only. Since $x\ge(2Z)^6$, this holds for $Z\ge Z_0$, with $Z_0\ge1$ depending
on $v$ only. Then some prime $p_0\equiv g\pmod L$ has $v(p_0/x)\ne0$, so $x/2<p_0<x$.
\end{proof}

We fix a smooth $u:(0,\infty)\to[0,1]$ with support in $(\frac13,2)$ and $u=1$ on $[\frac12,1]$, let
$C_u$ be its constant from Lemma~\ref{lem:grh}, and put $C_1:=\max(48,16C_u)$.

\begin{lemma}[A large subset with no character close to $1$]\label{lem:gap}
Assume GRH. There is $X_1$ with the following property. Let $x\ge X_1$, let $M\ge2$ be an integer,
and let $P$ be a non-empty finite set of primes in $(x/2,x]$, each prime to $M$, with
\begin{equation}\label{eq:gaphyp}
\sqrt x(\log x)^2\log(Mx)\le|P|/C_1.
\end{equation}
Then there is $S\subseteq P$ with $|S|\ge|P|/2$ such that, if $D$ is the subgroup of
$(\Z/M\Z)^\times$ generated by the residues of the elements of $S$, every non-trivial character $\psi$
of $D$ satisfies
\[
\sum_{p\in S}\nm{\psi(p)}\ \ge\ |S|\cdot\frac{|P|}{100\,C_1\,x\log x}.
\]
\end{lemma}

\begin{proof}
Put $N:=|P|$, $G:=(\Z/M\Z)^\times$, $E:=\sqrt x(\log x)^2\log(Mx)$, $r_0:=1/(100\log x)$ and
$K:=C_1x/N$; then $K\ge C_1$, because $N\le x$. We take $X_1\ge 2\ee^4$; for $x\ge X_1$ we then have
$\log(3M)\le\log(Mx)$, $\log(x/2)\ge1$ and $2\pi r_0\le\frac12$. For $T\subseteq P$ let
$D_T\le G$ be the subgroup generated by $T$, and for a character $\psi$ of $D_T$ put
$d_T(\psi):=|T|^{-1}\sum_{p\in T}\nm{\psi(p)}$ and $U_T:=\{\psi: d_T(\psi)\le r_0\}$.

\emph{Step 1: if $|T|\ge N/2$, then $[G:D_T]\le K$ and $|U_T|\le K$.} Let $\chi_1,\dots,\chi_j$ be
distinct characters of $G$ with $\sum_{p\in T}\nm{\chi_i(p)}\le r_0|T|$ for each $i$. For $|z|=1$ we
have $\re z\ge1-2\pi\nm z$ (as $1-\cos\theta\le|\theta|$ for $|\theta|\le\pi$), so
$\sum_{p\in T}\re\sum_i\chi_i(p)\ge j|T|(1-2\pi r_0)\ge j|T|/2$. For $p\in T$ we have $u(p/x)=1$ and
$\log p/\log(x/2)\ge1$, and all terms below are non-negative, so by Cauchy--Schwarz
\[
\Bigl(\frac{j|T|}2\Bigr)^2\le|T|\sum_{p\in T}\Bigl|\sum_i\chi_i(p)\Bigr|^2\le\frac{|T|}{\log(x/2)}
\sum_{i,i'}\sum_pu(p/x)(\log p)\,\chi_i\overline{\chi_{i'}}(p).
\]
For $i=i'$ the inner sum is at most $\sum_{p<2x}\log p\le2x\log4<3x$, by Chebyshev's bound
$\prod_{p\le y}p\le4^y$. For $i\ne i'$, $\chi_i\overline{\chi_{i'}}$ is a non-principal character
modulo $M$, and the inner sum is at most $C_u\sqrt x(\log x)^2\log(3M)\le C_uE\le N/16$ in absolute
value, by Lemma~\ref{lem:grh} and \eqref{eq:gaphyp}. Hence $j^2|T|/4\le(3xj+j^2N/16)/\log(x/2)$; with
$|T|\ge N/2$ and $\log(x/2)\ge1$ this gives $j(N/8-N/16)\le3x$, that is $j\le48x/N\le K$. Applied to
the characters of $G$ trivial on $D_T$ (where the sums vanish; there are $[G:D_T]$ of them), and to
one extension to $G$ of each $\psi\in U_T$ (characters of a subgroup of a finite abelian group
extend, and distinct $\psi$ have distinct extensions), this proves Step 1.

\emph{Step 2: removing subgroups of characters close to $1$.} Put $T_0:=P$. As long as $U_{T_i}$
contains a non-trivial subgroup $W$ of the character group of $D_{T_i}$, choose one and put
$T_{i+1}:=\{p\in T_i:\psi(p)=1\text{ for all }\psi\in W\}$. For a removed $p$ the map $\psi\mapsto\psi(p)$
is a non-trivial homomorphism from $W$ onto the group of $l$-th roots of unity for some $l\ge2$, each
value being taken $|W|/l$ times, so
\[
\sum_{\psi\in W}\nm{\psi(p)}=\frac{|W|}{l}\sum_{k=0}^{l-1}\Bigl\|\frac kl\Bigr\|=|W|\frac{\lfloor
l^2/4\rfloor}{l^2}\ge\frac29|W| .
\]
Summing over the removed $p$ and comparing with $\sum_{\psi\in W}\sum_{p\in T_i}\nm{\psi(p)}\le|W|r_0|T_i|$
gives $|T_i\setminus T_{i+1}|\le\frac92r_0|T_i|\le\frac92r_0N$. Every element of $D_{T_{i+1}}$ lies in
the kernel of every $\psi\in W$, and some $\psi\in W$ is non-trivial, so $D_{T_{i+1}}$ is a proper
subgroup of $D_{T_i}$ and $[G:D_{T_{i+1}}]\ge2[G:D_{T_i}]$; hence $[G:D_{T_i}]\ge 2^i$. Let
$i^*:=\lfloor\log_2K\rfloor+1\le\log_2(2C_1x)$. Enlarging $X_1$ (depending on $C_1$ only) we may
assume $\frac92r_0i^*\le\frac12$, since $\frac92r_0\log_2(2C_1x)\to\frac{9}{200\log2}<0.07$. Then
$|T_i|\ge N(1-\frac92r_0i)\ge N/2$ for every $i\le i^*$ that is reached, so Step 1 gives
$2^i\le[G:D_{T_i}]\le K$, that is $i\le\log_2K<i^*$. Hence the process stops at some $i<i^*$; put
$S:=T_i$ and $D:=D_S$. Then $|S|\ge N/2$ and $U_S$ contains no non-trivial subgroup.

\emph{Step 3: the gap.} Let $\psi\ne1$ be a character of $D$ with $d_S(\psi)<r_0/K$, and put
$k:=\lfloor K\rfloor\ge1$. For $0\le i\le k$, $d_S(\psi^i)\le i\,d_S(\psi)<r_0$, so
$\psi^0,\dots,\psi^k\in U_S$. If these are distinct, $|U_S|\ge k+1>K$, against Step 1. Otherwise
$\psi$ has order at most $k$, and the non-trivial subgroup generated by $\psi$ lies in $U_S$, against
Step 2. So $d_S(\psi)\ge r_0/K=N/(100C_1x\log x)$ for every $\psi\ne1$.
\end{proof}

\section{Subset products}\label{sec:subset}

\begin{lemma}[Chernoff]\label{lem:chernoff}
Let $Y$ be a finite sum of independent random variables with values in $\{0,1\}$, $\mu:=\Ex Y>0$ and
$0<\delta\le1$. Then $\Prob[Y>(1+\delta)\mu]\le\ee^{-\delta^2\mu/3}$ and
$\Prob[Y<(1-\delta)\mu]\le\ee^{-\delta^2\mu/2}$.
\end{lemma}

\begin{proof}
This is standard \cite[Chapter~4]{MU}; we recall the argument. If $Y=\sum Y_i$ with
$\Prob[Y_i=1]=\rho_i$, then $\Ex\ee^{tY}=\prod(1-\rho_i+\rho_i\ee^t)\le\exp(\mu(\ee^t-1))$ for real $t$.
With $t=\log(1+\delta)$, Markov's inequality gives $\Prob[Y\ge(1+\delta)\mu]\le\exp(\mu(\delta-
(1+\delta)\log(1+\delta)))$, and $(1+\delta)\log(1+\delta)-\delta\ge\delta^2/3$ on $[0,1]$ (the
difference vanishes at $0$, and its derivative $\log(1+\delta)-2\delta/3$ is non-negative on $[0,1]$,
being concave with non-negative values at $0$ and $1$). For $\delta<1$, Markov's inequality applied
to $\ee^{-tY}$ with $t=-\log(1-\delta)$ gives
$\Prob[Y\le(1-\delta)\mu]\le\exp(-\mu(\delta+(1-\delta)\log(1-\delta)))$, and
$\delta+(1-\delta)\log(1-\delta)\ge\delta^2/2$ (the derivative of the difference is
$-\log(1-\delta)-\delta\ge0$). For $\delta=1$ the event $Y<0$ is empty.
\end{proof}

\begin{lemma}[Many subsets with product $1$]\label{lem:subset}
Let $M\ge2$, let $S$ be a finite set of positive integers prime to $M$, and let $D$ be the subgroup of
$(\Z/M\Z)^\times$ generated by the residues of the elements of $S$. Let $\gamma>0$, $0<\delta\le1$,
and let $k\ge1$ be an integer with
\[
2k\le|S|,\qquad\log(8M)\le4\gamma^2k,\qquad\log(8M)\le\delta^2k/3.
\]
Suppose that every non-trivial character $\psi$ of $D$ satisfies $\sum_{p\in S}\nm{\psi(p)}\ge\gamma|S|$.
Then at least $(|S|/k)^{(1-\delta)k}/(2M)$ sets $B\subseteq S$ satisfy $\prod B\equiv1\pmod M$ and
$(1-\delta)k\le|B|\le(1+\delta)k$.
\end{lemma}

\begin{proof}
Put $\rho:=k/|S|\le\frac12$, and let $\mathbf B\subseteq S$ contain each element of $S$ independently
with probability $\rho$. The residue of $\prod\mathbf B$ lies in $D$, so by orthogonality on $D$ and by
independence
\[
\Prob\Bigl[\prod\mathbf B\equiv1\Bigr]=\frac1{|D|}\sum_\psi\Ex\psi\Bigl(\prod\mathbf B\Bigr),\qquad
\Ex\psi\Bigl(\prod\mathbf B\Bigr)=\prod_{p\in S}\bigl(1-\rho+\rho\psi(p)\bigr),
\]
the sum running over the characters of $D$. For $|z|=1$,
$|1-\rho+\rho z|^2=1-2\rho(1-\rho)(1-\re z)\le\exp(-2\rho(1-\rho)(1-\re z))$, and $1-\re z\ge8\nm z^2$
(as $\sin(\pi s)\ge2s$ for $0\le s\le\frac12$). For $\psi\ne1$, by Cauchy--Schwarz,
$\sum_p\nm{\psi(p)}^2\ge\gamma^2|S|$, so with $1-\rho\ge\frac12$
\[
\Bigl|\Ex\psi\Bigl(\prod\mathbf B\Bigr)\Bigr|\le\exp\Bigl(-8\rho(1-\rho)\sum_p\nm{\psi(p)}^2\Bigr)\le
\exp(-4\gamma^2k)\le\frac1{8M}.
\]
There are fewer than $|D|$ such $\psi$, so $\Prob[\prod\mathbf B\equiv1]\ge(1-\frac18)/|D|\ge\frac7{8M}$.
By Lemma~\ref{lem:chernoff}, with $\Ex|\mathbf B|=k$, the probability that $|\mathbf B|<(1-\delta)k$
or $|\mathbf B|>(1+\delta)k$ is at most $2\ee^{-\delta^2k/3}\le\frac1{4M}$. So with probability at least
$\frac7{8M}-\frac1{4M}\ge\frac1{2M}$ the set $\mathbf B$ has product $\equiv1\pmod M$ and size in
$[(1-\delta)k,(1+\delta)k]$. A fixed $B$ of size $b\ge(1-\delta)k$ has probability
$\rho^b(1-\rho)^{|S|-b}\le\rho^{(1-\delta)k}$, so there are at least
$\frac1{2M}\rho^{-(1-\delta)k}$ such sets.
\end{proof}

\section{Compatible subfamilies}\label{sec:colour}

\begin{lemma}\label{lem:few}
For every $\eps>0$ there is $X_0$ such that $4^{\omega(M)}\le x^\eps$ for every real $x\ge X_0$ and
every integer $1\le M\le x^5$.
\end{lemma}

\begin{proof}
Let $R\ge2$ be an integer with $\log R\ge10\log4/\eps$, and $X_0:=\exp(2R\log4/\eps)$. At most $R$
prime factors of $M$ are at most $R$, and if $k_1$ of them exceed $R$, then $R^{k_1}\le M\le x^5$.
Hence $\omega(M)\log4\le R\log4+5\log4\cdot\log x/\log R\le\frac\eps2\log x+\frac\eps2\log x$ for
$x\ge X_0$.
\end{proof}

\begin{lemma}\label{lem:lift}
Let $\ell\ne3$ be a prime, $k\ge0$, and let $p,q$ be integers with $\ell\mid q-p$, $\ell^k\mid p^3-1$ and
$\ell^k\mid q^3-1$. Then $\ell^k\mid q-p$.
\end{lemma}

\begin{proof}
For $k=0$ there is nothing to prove. For $k\ge1$, $\ell^k$ divides $(q^3-1)-(p^3-1)=(q-p)(q^2+qp+p^2)$,
and $q^2+qp+p^2\equiv3p^2\pmod\ell$ is prime to $\ell$, because $\ell\ne3$ and $\ell\nmid p$ (as $\ell\mid
p^3-1$). So $\ell^k\mid q-p$.
\end{proof}

\begin{lemma}[Colourings]\label{lem:colour}
Let $K\ge1$ be an integer, $P$ a finite set, and for each $p\in P$ let $W(p)$ be a finite set of
natural numbers and $\mathrm{res}(\ell,p)$ a natural number for each $\ell$. Suppose that for every
$\ell$ the set $\{\mathrm{res}(\ell,p):p\in P,\ \ell\in W(p)\}$ has at most $K$ elements. Then there
is $P_1\subseteq P$ such that $\mathrm{res}(\ell,p)=\mathrm{res}(\ell,q)$ whenever $p,q\in P_1$ and
$\ell\in W(p)\cap W(q)$, and
\[
\sum_{p\in P}K^{-|W(p)|}\le|P_1| .
\]
\end{lemma}

\begin{proof}
Let $\Lambda:=\bigcup_pW(p)$, a finite set, and for $\ell\in\Lambda$ let $R_\ell$ be the set of the
hypothesis, so that $1\le|R_\ell|\le K$. Choose $c=(c_\ell)_{\ell\in\Lambda}$ uniformly at random in
$\prod_\ell R_\ell$, and let $P_1(c)$ be the set of $p\in P$ with $\mathrm{res}(\ell,p)=c_\ell$ for
every $\ell\in W(p)$; it has the required consistency. Since $\mathrm{res}(\ell,p)\in R_\ell$ and the
coordinates are independent, $\Prob[p\in P_1(c)]=\prod_{\ell\in W(p)}|R_\ell|^{-1}\ge K^{-|W(p)|}$. So
$\Ex|P_1(c)|\ge\sum_pK^{-|W(p)|}$, and some $c$ gives a set at least as large as the mean.
\end{proof}

\begin{lemma}[Chinese remainder theorem]\label{lem:crt}
Let $Q$ be a finite set of natural numbers and $m(p)\ge1$ for $p\in Q$, and suppose that
$p\equiv q\pmod{\gcd(m(p),m(q))}$ for all $p,q\in Q$. Then there is a natural number $g$ with
$g\equiv p\pmod{m(p)}$ for every $p\in Q$.
\end{lemma}

\begin{proof}
For each prime $\ell$ dividing some $m(p)$ choose $p_\ell\in Q$ with $v_\ell(m(p_\ell))$ maximal, and
let $g$ satisfy $g\equiv p_\ell\pmod{\ell^{v_\ell(m(p_\ell))}}$ for all these $\ell$. For $p\in Q$ and
$e:=v_\ell(m(p))$ we have $e\le v_\ell(\gcd(m(p),m(p_\ell)))$, so $g\equiv p_\ell\equiv p\pmod{\ell^e}$;
hence $g\equiv p\pmod{m(p)}$.
\end{proof}

\begin{lemma}[Compatible subfamilies for $p^3-1$]\label{lem:cubic}
Let $r$ be a prime and $c$ an integer with $0\le c<r$, $c^3\equiv1\pmod r$ and $c\ne1$, and let
$\eps>0$. There is $X_0$ such that for every $x\ge X_0$ and every finite set $P_0$ of primes $p\le x$
with $p\equiv11\pmod{12}$ and $p\equiv c\pmod r$, there are $P_1\subseteq P_0$ with
$|P_1|\ge x^{-\eps}|P_0|$ and a natural number $g$ with $g\equiv p\pmod{p^3-1}$ for every $p\in P_1$.
\end{lemma}

\begin{lemma}[Compatible subfamilies for $(p+1)(p^3-1)$]\label{lem:quartic}
Let $\eps>0$. There is $X_0$ such that for every $x\ge X_0$ and every finite set $P_0$ of primes
$p\le x$ with $p\equiv11\pmod{72}$, there are $P_1\subseteq P_0$ with $|P_1|\ge x^{-\eps}|P_0|$ and a
natural number $g$ with $g\equiv p\pmod{(p+1)(p^3-1)}$ for every $p\in P_1$.
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:cubic} and~\ref{lem:quartic}]
Let $F(t)=t^3-1$ in the first case and $F(t)=(t+1)(t^3-1)$ in the second. Let $X_0\ge2$ be the
constant of Lemma~\ref{lem:few} for $\eps$, and $x\ge X_0$. For $p\in P_0$ we have $1\le F(p)\le2p^4\le
x^5$. Let $W(p)$ be the set of primes $\ell\ge5$ dividing $F(p)$, and $\mathrm{res}(\ell,p):=p\bmod\ell$.
If $\ell\in W(p)$, then $p\bmod\ell$ is a root of the reduction of $F$ modulo $\ell$, a non-zero
polynomial of degree at most $4$; so the hypothesis of Lemma~\ref{lem:colour} holds with $K=4$. That
lemma and Lemma~\ref{lem:few} (with $|W(p)|\le\omega(F(p))$) give a consistent $P_1$ with
$|P_1|\ge\sum_{p\in P_0}4^{-\omega(F(p))}\ge x^{-\eps}|P_0|$.

We show that $p\equiv q\pmod{\gcd(F(p),F(q))}$ for $p,q\in P_1$; then Lemma~\ref{lem:crt} gives $g$.
Let $\ell^e$ divide $F(p)$ and $F(q)$, with $e\ge1$.

\emph{$\ell=2$ and $\ell=3$.} In the first case $p\equiv3\pmod4$ and $p\equiv2\pmod3$, so $p-1\equiv
2\pmod 4$, $p^2+p+1$ is odd and $p^2+p+1\equiv p-1\equiv1\pmod3$: hence $v_2(p^3-1)=1$ and
$3\nmid p^3-1$. So $\ell=2$, $e=1$, and $p,q$ are both odd. In the second case $p\equiv3\pmod8$ and
$p\equiv2\pmod9$, so $v_2(p+1)=2$, $v_2(p-1)=1$, $p^2+p+1$ is odd, $v_3(p+1)=1$ and $3\nmid(p-1)(p^2+p+1)$:
hence $v_2(F(p))=3$ and $v_3(F(p))=1$, and $p\equiv q\pmod 8$, $p\equiv q\pmod 3$.

\emph{$\ell\ge5$.} Then $\ell\in W(p)\cap W(q)$, so $p\equiv q\pmod\ell$ by consistency. In the first
case Lemma~\ref{lem:lift} gives $\ell^e\mid q-p$. In the second case, if $\ell\mid p+1$ then
$p^3-1\equiv-2\not\equiv0\pmod\ell$, so $\ell^e\mid p+1$; also $q\equiv p\equiv-1\pmod\ell$, so likewise
$\ell^e\mid q+1$, and $\ell^e\mid q-p$. If $\ell\nmid p+1$, then $\ell\nmid q+1$, so $\ell^e$ divides
$p^3-1$ and $q^3-1$, and Lemma~\ref{lem:lift} applies.
\end{proof}

\begin{remark}\label{rem:rc}
The proof of Lemma~\ref{lem:cubic} does not use the condition $p\equiv c\pmod r$ or the hypotheses on
$r$ and $c$: the conclusion holds for every finite set of primes $p\le x$ with $p\equiv11\pmod{12}$.
The lemma is stated with these hypotheses because that is the form in which it is used, and in which
it was formalised. In the proof of Theorem~\ref{thm:agr} the condition $p\equiv c\pmod r$ is used
elsewhere: it puts the root prime in the class $c$ (Proposition~\ref{prop:engine}) and gives the
polynomial congruence (Proposition~\ref{prop:cubic}).
\end{remark}

\section{The counts}\label{sec:counts}

\begin{lemma}[From one height to all heights]\label{lem:interp}
Let $Q$ be a property of natural numbers and $a,\kappa,e>0$. Suppose that for all large $x$ there are
an integer $k$ with $x^a\le k\le x^a+1$ and a finite set $\cB$ of natural numbers $n$ with $Q(n)$ and
$n\le x^{ek}$, such that $|\cB|\ge x^{\kappa k}$. Then for every $\eps>0$ and all large $T$,
$\#\{n\le T:Q(n)\}\ge T^{\kappa/e-\eps}$.
\end{lemma}

\begin{proof}
The function $h(x):=e(x^a+1)\log x$ is continuous and increasing on $[1,\infty)$ and tends to
infinity. Choose $x_1\ge3$ such that the hypothesis holds for $x\ge x_1$ and $x_1^a\ge\kappa/(e\eps)$.
For $T\ge\exp h(x_1)$ the intermediate value theorem gives $x\ge x_1$ with $h(x)=\log T$. Every
$n\in\cB$ then has $n\le x^{ek}\le x^{e(x^a+1)}=T$, so $\#\{n\le T:Q(n)\}\ge|\cB|\ge\exp(\kappa
x^a\log x)$, while $T^{\kappa/e-\eps}=\exp((\kappa-e\eps)(x^a+1)\log x)$; and $(\kappa-e\eps)(x^a+1)\le
\kappa x^a$ because $\kappa\le e\eps(x^a+1)$.
\end{proof}

\begin{proposition}[The count with a root prime]\label{prop:engine}
Assume GRH. Let $f$ be a function from the positive integers to the natural numbers, $\cC$ a property
of primes and $r\ge1$, $c$ integers, with:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f(t)\ge2$ for every integer $t\ge3$, and $f(t)\le2t^4$ for every $t\ge1$;
\item $\gcd(t,f(t))=1$ for every $t\ge1$, and $f(b)\mid f(a)$ for all $a,b\ge1$ with $a\equiv b\pmod{f(b)}$;
\item every prime $p$ with $\cC(p)$ has $r\mid f(p)$ and $p\bmod r=c$;
\item for every $\eps>0$ there is $X_0$ such that for every $x\ge X_0$ and every finite set $P_0$ of
primes $p\le x$ with $\cC(p)$, there are $P_1\subseteq P_0$ with $|P_1|\ge x^{-\eps}|P_0|$ and a natural
number $g$ with $g\equiv p\pmod{f(p)}$ for every $p\in P_1$.
\end{enumerate}
Let $(\sigma,\beta)$ be admissible and assume $\Sup(\cC,f;\sigma,\beta)$. Then for every $\eps'>0$ and
all large $T$ at least $T^{1-\sigma-3\beta-\eps'}$ integers $n\le T$ are squarefree and composite and
satisfy $f(q)\mid n-q$ and $q\bmod r=c$ for every prime $q\mid n$.
\end{proposition}

\begin{proof}
Let $\eps'>0$ and fix
\[
\eps:=\min\Bigl(\frac{\eps'}{34},\ \frac{1/2-\sigma-\beta}{40},\ \frac{1-\sigma-3\beta}{40}\Bigr),
\]
so that $\sigma+\beta+4\eps<\frac12$, $\sigma+3\beta+13\eps<1$, $\kappa:=1-\sigma-3\beta-15\eps>0$
and $\eps<1$. Put $a:=\sigma+2\beta+9\eps$. Let $x$ be large; each use of ``$x$ large'' below depends
only on $\sigma,\beta,\eps$, $f$, $\cC$ and the constants of Lemmas~\ref{lem:prime} and~\ref{lem:gap}.

\emph{The pool.} Let $P_0$ be the set of primes $p\in(x/2,x]$ with $\cC(p)$ and $\Pp(f(p))\le x^\sigma$.
By $\Sup(\cC,f;\sigma,\beta)$, $|P_0|\ge x^{1-\beta-\eps}$. By (iv) there are $P_1\subseteq P_0$ with
$|P_1|\ge x^{1-\beta-2\eps}$, in particular $P_1\ne\emptyset$, and $g$ with $g\equiv p\pmod{f(p)}$ for
$p\in P_1$. Let $L:=\lcm_{p\in P_1}f(p)$; then $L\ge2$ by (i), and $g$ is prime to $L$, because $g\equiv
p$ is prime to $f(p)$ for each $p\in P_1$ by (ii). Every prime power $\ell^{E}\,\|\,L$ divides some
$f(p)\le2x^4$, and $\ell\le x^\sigma$; so $\log L\le x^\sigma\log(2x^4)\le5x^\sigma\log x$.

\emph{The root prime.} Lemma~\ref{lem:prime} with $Z=x$ gives a prime $p_0\equiv g\pmod L$ with
$(Lx)^6/2<p_0<(Lx)^6$; so $p_0>x$ and $\log p_0\le6\log(Lx)\le36x^\sigma\log x$. Put $M:=f(p_0)$; then
$M\ge2$ and $\log M\le\log(2p_0^4)\le150x^\sigma\log x$. For $p\in P_1$, $p_0\equiv g\equiv p\pmod{f(p)}$,
so $f(p)\mid f(p_0)$ by (ii): hence $L\mid M$. Also $r\mid f(p)\mid L$ and $g\equiv p\pmod{f(p)}$ give
$p_0\equiv g\equiv p\pmod r$ for any $p\in P_1$, so $p_0\bmod r=c$ by (iii).

\emph{Deleting the primes dividing $M$.} The primes of $P_1$ dividing $M$ exceed $x/2$ and their
product divides $M$, so there are at most $\log M/\log(x/2)\le300x^\sigma$ of them. As
$\sigma<1-\beta-2\eps$, this is at most $|P_1|/2$ for $x$ large, and the set $P_2$ of the $p\in P_1$
with $p\nmid M$ has $N:=|P_2|\ge|P_1|/2\ge x^{1-\beta-3\eps}$. Each $p\in P_2$ is prime to $M$, lies in
$(x/2,x]$, and has $f(p)\mid M$.

\emph{The gap.} For $x$ large,
\[
\sqrt x(\log x)^2\log(Mx)\le151x^{1/2+\sigma}(\log x)^3\le x^{1-\beta-3\eps}/C_1\le N/C_1,
\]
because $\frac12+\sigma<1-\beta-3\eps$. Lemma~\ref{lem:gap} gives $S\subseteq
P_2$ with $|S|\ge N/2\ge x^{1-\beta-3\eps}/2$, and every non-trivial character $\psi$ of the subgroup
$D$ of $(\Z/M\Z)^\times$ generated by $S$ satisfies $\sum_{p\in S}\nm{\psi(p)}\ge\gamma|S|$ with
$\gamma:=N/(100C_1x\log x)\ge x^{-\beta-4\eps}$.

\emph{The subsets.} Let $k:=\lceil x^a\rceil$. Then $4\gamma^2k\ge4x^{\sigma+\eps}$ and $\eps^2k/3\ge
\eps^2x^{\sigma+9\eps}/3$, both at least $\log(8M)$ for $x$ large; and $2k\le4x^a\le|S|$ for $x$
large, because $a<1-\beta-3\eps$, that is, $\sigma+3\beta+12\eps<1$. Lemma~\ref{lem:subset} with
$\delta=\eps$ gives a family $\cB$ of at least $(|S|/k)^{(1-\eps)k}/(2M)$ sets $B\subseteq S$ with
$\prod B\equiv1\pmod M$ and $(1-\eps)k\le|B|\le(1+\eps)k$.

\emph{The integers.} For $B\in\cB$ put $n_B:=p_0\prod B$. It is squarefree, as $p_0>x\ge p$ for
$p\in B$, and composite, as $|B|\ge1$. At $q=p_0$: $n_B-p_0=p_0(\prod B-1)$ and $M=f(p_0)\mid\prod B-1$.
At $q=p\in B$: $n_B\equiv p_0\pmod M$, and $f(p)\mid M$, so $n_B\equiv p_0\equiv g\equiv p\pmod{f(p)}$.
Every prime factor $q$ has $q\bmod r=c$, by (iii) and the choice of $p_0$. Distinct $B$ give distinct
$n_B=p_0\prod B$.

\emph{Sizes.} $\log n_B\le36x^\sigma\log x+(1+\eps)k\log x\le(1+2\eps)k\log x$ for $x$ large, as
$36x^\sigma\le\eps k$. Further $|S|/k\ge x^{1-\beta-3\eps}/(4x^a)\ge x^{1-\sigma-3\beta-13\eps}$ and
$\log(2M)\le\eps k\log x$ for $x$ large, so, as $1-\sigma-3\beta-13\eps\le1$,
\[
\log|\cB|\ge\bigl((1-\eps)(1-\sigma-3\beta-13\eps)-\eps\bigr)k\log x\ge\kappa\,k\log x .
\]
So for all large $x$ there are $k$ with $x^a\le k\le x^a+1$ and at least $x^{\kappa k}$ integers with the
required properties, each at most $x^{(1+2\eps)k}$. Lemma~\ref{lem:interp} with $e=1+2\eps$ and
$\eps'/2$ in place of $\eps$ gives at least $T^{\kappa/(1+2\eps)-\eps'/2}$ of them up to $T$, for all
large $T$; and $\kappa/(1+2\eps)\ge\kappa(1-2\eps)\ge1-\sigma-3\beta-17\eps\ge1-\sigma-3\beta-\eps'/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}]
(a) Let $\eps'>0$ and $\eps:=\min(\eps'/11,(\frac12-\sigma-\beta)/40,(1-\sigma-3\beta)/40)$. Let $x$ be
large and let $P_0$ be the set of primes $p\in(x/2,x]$ with $\Pp(N^{(m)}_p)\le x^\sigma$; then
$|P_0|\ge x^{1-\beta-\eps}$. Let $L:=\lcm_{p\in P_0}N^{(m)}_p$. Every prime factor of $L$ is at most
$x^\sigma<x/2<p$ for $p\in P_0$, so $p\nmid L$, and $p^r-1\mid N^{(m)}_p\mid L$ for $r\le m$: thus
$P_0\subseteq P(m,L)$. As $N^{(m)}_p\le\prod_{r\le m}p^r\le x^{m^2}$, $\log L\le m^2x^\sigma\log x$; and
$L\ge2$. Lemma~\ref{lem:gap} applies to $P_0$ with $M=L$, because
$\sqrt x(\log x)^2\log(Lx)\le2m^2x^{1/2+\sigma}(\log x)^3\le x^{1-\beta-\eps}/C_1$ for $x$ large; it
gives $S\subseteq P_0$ with $|S|\ge|P_0|/2$ and the gap $\gamma\ge x^{-\beta-\eps}/(100C_1\log x)\ge
x^{-\beta-2\eps}$. With $k:=\lceil x^{\sigma+2\beta+5\eps}\rceil$ we have $4\gamma^2k\ge4x^{\sigma+\eps}
\ge\log(8L)$, $\eps^2k/3\ge\log(8L)$ and $2k\le|S|$ (as $\sigma+3\beta+6\eps<1$) for $x$ large, and
Lemma~\ref{lem:subset} with $\delta=\eps$ gives at least $(|S|/k)^{(1-\eps)k}/(2L)$ sets $B\subseteq S$
with $\prod B\equiv1\pmod L$ and $(1-\eps)k\le|B|\le(1+\eps)k$. For such $B$, $n_B:=\prod B$ is
squarefree, $\equiv1\pmod L$, has all its prime factors in $P(m,L)$, and has $|B|\ge2$ prime factors
for $x$ large; by Lemma~\ref{lem:howecon} it is a rigid Carmichael number of order $m$. Distinct $B$
give distinct $n_B\le x^{(1+\eps)k}$. Since $|S|/k\ge x^{1-\sigma-3\beta-7\eps}$ and $\log(2L)\le
\eps k\log x$ for $x$ large, their number is at least $x^{(1-\sigma-3\beta-9\eps)k}$. Lemma~\ref{lem:interp}
with $e=1+\eps$ gives, for all large $T$, at least $T^{(1-\sigma-3\beta-9\eps)/(1+\eps)-\eps}\ge
T^{1-\sigma-3\beta-11\eps}\ge T^{1-\sigma-3\beta-\eps'}$ rigid Carmichael numbers of order $m$ up to $T$.

(b) By Proposition~\ref{prop:local}(a), $N^{(3)}_p=(p+1)(p^3-1)$ for every prime $p$, so the
hypothesis of (b) is that of (a) at $m=3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:agr} and Corollary~\ref{cor:seven}]
Apply Proposition~\ref{prop:engine} with $f(p)=p^3-1$, $\cC(p)$: $p\equiv11\pmod{12}$ and $p\equiv c\pmod
r$, and the given $r$, $c$. Condition (i) is clear; (ii) holds because $\gcd(p,p^3-1)=1$ and $a\equiv
b\pmod{b^3-1}$ implies $a^3-1\equiv b^3-1\equiv0$; (iii) holds because $p\equiv c$ gives $p^3\equiv c^3
\equiv1\pmod r$; (iv) is Lemma~\ref{lem:cubic}. The integers $n$ obtained are squarefree and composite,
and every prime $q\mid n$ has $q\equiv c\pmod r$ and $q^3-1\mid n-q$. By Proposition~\ref{prop:cubic},
$n\equiv c\pmod r$ and $n$ is a counterexample to Agrawal's conjecture at $r$. For the corollary take
$r=7$, $c=2$ ($2^3=8\equiv1\pmod 7$); the conditions $p\equiv11\pmod{12}$ and $p\equiv2\pmod7$ together
say $p\equiv23\pmod{84}$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:frob} and~\ref{thm:443}]
Apply Proposition~\ref{prop:engine} with $f(p)=(p+1)(p^3-1)$. Condition (i) holds since
$(p+1)(p^3-1)=p^4+p^3-p-1\le2p^4$, and (ii) as before, since $f(t)\equiv-1\pmod t$ and $a\equiv
b\pmod{f(b)}$ gives $f(a)\equiv f(b)\equiv0\pmod{f(b)}$, $f$ being a polynomial with integer
coefficients. For Theorem~\ref{thm:frob} take $\cC(p)$:
$p\equiv11\pmod{72}$, and $(r,c)=(1,0)$, so that (iii) is empty; (iv) is Lemma~\ref{lem:quartic}. The
integers obtained are squarefree, composite and satisfy $n\equiv q\pmod{(q+1)(q^3-1)}$ at every prime
$q\mid n$: they are of Frobenius type, and Lemma~\ref{lem:frobprop} gives the rest. For
Theorem~\ref{thm:443} take $\cC(p)$: $p\equiv443\pmod{504}$, and $(r,c)=(7,2)$. Since $443\equiv 2
\pmod 7$, every such $p$ has $p^3\equiv1\pmod 7$, so $7\mid f(p)$, which is (iii); and since $443\equiv
11\pmod{72}$, Lemma~\ref{lem:quartic} gives (iv). The integers obtained are of Frobenius type, every
prime factor $q$ is $\equiv2\pmod 7$, and $q^3-1\mid(q+1)(q^3-1)\mid n-q$. Proposition~\ref{prop:cubic}
with $(r,c)=(7,2)$ and Lemma~\ref{lem:frobprop} give the rest.
\end{proof}

\begin{remark}[Mixed types]\label{rem:mixed}
In Proposition~\ref{prop:engine} the root prime always satisfies $n_B\equiv p_0\pmod{f(p_0)}$; for
$f(p)=(p+1)(p^3-1)$ this says that it is of type $(a,b)=(1,1)$ in the sense of
Proposition~\ref{prop:local}, and for $f(p)=p^3-1$ that $b=1$. Numbers produced through a root prime are never rigid; rigid numbers come from the proof of
Theorem~\ref{thm:rigid}, which has no root prime.
\end{remark}

\section{Howe's construction under GRH}\label{sec:G}

\begin{proposition}\label{prop:G}
Assume GRH and let $\eta>0$. There is $X_0$ such that the following holds for all integers $m\ge1$
and $L\ge2$ and every real $x\ge X_0$. If $P$ is a finite set of primes of $P(m,L)$ lying in $(x/2,x]$
with
\begin{equation}\label{eq:Gcond}
x^{1/2+\eta}\log(Lx)\le|P|\qquad\text{and}\qquad x^{2+\eta}\log L\le|P|^3,
\end{equation}
then $C(m,L)$ contains an element with at least two prime factors, all of them in $P$.
\end{proposition}

\begin{proof}
Put $N:=|P|\ge1$. The primes of $P$ do not divide $L$, so they are prime to $L$. By the first condition,
$\sqrt x(\log x)^2\log(Lx)\le N/C_1$ as soon as $C_1(\log x)^2\le x^\eta$, which holds for $x$ large
depending on $\eta$ only. Lemma~\ref{lem:gap} with $M=L$ gives $S\subseteq P$ with $|S|\ge N/2$ and the gap
$\gamma:=N/(100C_1x\log x)$ for the characters of the group generated by $S$; note $\gamma\le
1/(100\log x)$. Let $k:=\lceil 2500C_1^2x^2(\log x)^2\log(8L)/N^2\rceil$, so that $4\gamma^2k\ge\log(8L)$;
since $\gamma<1/100$, also $k\ge12\log(8L)$ and $k\ge4$. We check $2k\le|S|$, for which $k\le N/4$
suffices. As $\log(8L)\le4\log L$ and $k\le1+10^4C_1^2x^2(\log x)^2\log L/N^2$, it suffices that
$N^3\ge4N^2+4\cdot10^4C_1^2x^2(\log x)^2\log L$. Here $4N^2\le N^3/2$ because $N\ge x^{1/2}\ge8$, and
$4\cdot10^4C_1^2x^2(\log x)^2\log L\le N^3/2$ by the second condition as soon as $8\cdot10^4C_1^2(\log
x)^2\le x^\eta$. Lemma~\ref{lem:subset} with $\delta=\frac12$ (note $\log(8L)\le k/12$) gives a set
$B\subseteq S$ with $\prod B\equiv1\pmod L$ and $|B|\ge k/2\ge2$. Then $n:=\prod B$ is squarefree,
$n>1$, $n\equiv1\pmod L$, and its prime factors lie in $P\subseteq P(m,L)$.
\end{proof}

By Lemma~\ref{lem:howecon} the element found is a rigid Carmichael number of order $m$. The statement is
empty for $\eta\ge\frac12$, since then the first condition of \eqref{eq:Gcond} exceeds $x\ge|P|$. Up to
factors $x^{o(1)}$, \eqref{eq:Gcond} asks for $N\ge\max(\sqrt x\log L,\ x^{2/3}(\log L)^{1/3})$, while
Howe's heuristic \cite[Section~3]{How} expects elements of $C(m,L)$ as soon as $N$ exceeds about
$\log_2\varphi(L)$. The ratio of the two thresholds is at least $x^{1/2+o(1)}$: it is $x^{1/2+o(1)}$ when
$\log L\ge x^{1/4}$, and $x^{2/3+o(1)}(\log L)^{-2/3}$ when $\log L\le x^{1/4}$.

Howe's heuristic rests on the following assumption \cite[p.~1714]{How}: ``Suppose $f$ is an element of
$\Z[x]$ with $f(0)\ne0$. Then there exist real numbers $u$ and $v$ with $1<v<u$ such that for all
sufficiently large $y$, there are at least $y^v$ primes $q$ less than $y^u$ such that $f(q)$ is
$y$-smooth.'' (There, $y$-smooth means that every prime divisor is at most $y$.) At order three the
relevant polynomial is $f(x)=\lcm(x-1,x^2-1,x^3-1)=(x^2-1)(x^2+x+1)$.

\begin{corollary}\label{cor:assumption}
Assume GRH. Let $u,v$ be real numbers with $1<v<u$,
\begin{equation}\label{eq:uv}
\frac vu-\frac1v>\frac12\qquad\text{and}\qquad\frac{3v}u-\frac1v>2,
\end{equation}
and suppose that for all large $y$ at least $y^v$ primes $q<y^u$ have every prime factor of
$(q^2-1)(q^2+q+1)$ at most $y$. Then there are infinitely many rigid Carmichael numbers of order three.
\end{corollary}

\begin{proof}
From \eqref{eq:uv} and $u/v>1$ we get $\frac u2<v-\frac uv<v-1$ and $2u<3v-\frac uv<3v-1$, so
\begin{equation}\label{eq:uvweak}
v>\frac u2+1\qquad\text{and}\qquad 3v>2u+1 .
\end{equation}
Only \eqref{eq:uvweak} and $v>1$ are used below. Choose $\eta>0$ with $\frac u2+1+u\eta<v$ and
$2u+1+u\eta<3v$, and let $X_0$ be the constant of Proposition~\ref{prop:G} for $\eta$. Let $y$ be large
and let $Q$ be the set of primes $q<y^u$ with $f(q):=(q^2-1)(q^2+q+1)$ free of prime factors larger than
$y$; so $|Q|\ge y^v$. At most $y^v/2$ elements of $Q$ are smaller than $y^v/2$, so at least $y^v/2$ lie in
$[y^v/2,y^u)$. The intervals $(x_j/2,x_j]$ with $x_j=y^u2^{-j}$, $0\le j\le u\log_2y$, cover $[1,y^u]$;
there are at most $2u\log_2y$ of them, so one of them, say with $x=x_j$, contains a set $P$ of at least
$y^v/(4u\log_2y)$ primes of $Q\cap[y^v/2,y^u)$. Then $y^v/2\le x\le y^u$.

Let $L:=\lcm_{q\in P}f(q)$. By Proposition~\ref{prop:local}(a), $f(q)=N_q$, so $q^r-1\mid L$ for $r\le3$;
and every prime factor of $L$ is at most $y<x/2<q$ (as $v>1$ and $y$ is large), so $q\nmid L$. Thus
$P\subseteq P(3,L)$. Further $\log L\le y\log(2x^4)\le6uy\log y$ and $L\ge2$. Now, with $x\le y^u$,
\begin{align*}
x^{1/2+\eta}\log(Lx)&\le7uy^{u/2+u\eta+1}\log y\le\frac{y^v}{4u\log_2y}\le|P|,\\
x^{2+\eta}\log L&\le6uy^{2u+u\eta+1}\log y\le\frac{y^{3v}}{(4u\log_2y)^3}\le|P|^3
\end{align*}
for $y$ large, by the choice of $\eta$. Also $x\ge y^v/2\ge X_0$. Proposition~\ref{prop:G} gives an element
$n\in C(3,L)$ with at least two prime factors, all in $(x/2,x]$; so $n$ is not prime, $n>x^2/4\ge y^{2v}/16$,
and $n$ is a rigid Carmichael number of order three by Lemma~\ref{lem:howecon}. As $y\to\infty$ these
$n$ are unbounded.
\end{proof}

\begin{remark}\label{rem:assumption}
The proof gives the conclusion under $1<v$ and \eqref{eq:uvweak}, a range that strictly contains the
one given by \eqref{eq:uv} (for example $(u,v)=(3.9,3)$ satisfies \eqref{eq:uvweak} but not the first
inequality of \eqref{eq:uv}); the stronger form has not been formalised. Neither range is the full
range $1<v<u$ of Howe's assumption: for $(u,v)=(4,2)$ both fail, and we do not know whether Howe's
assumption in its full range, with GRH, implies the existence of a Carmichael number of order three.
The corollary gives infinitely many such numbers, not a count for all large $T$.
\end{remark}

\section{A form without GRH}\label{sec:dav}

\begin{lemma}\label{lem:dav}
Let $G$ be a finite abelian group of exponent $\lambda$, and let $k\ge\lambda(1+\log|G|)$. Every
sequence $s_1,\dots,s_k$ of elements of $G$ has a non-empty subsequence whose product is the identity.
\end{lemma}

\begin{proof}
This is the argument of Alford, Granville and Pomerance \cite[proof of Theorem~1.1]{AGP}, in the weak
form of Banks and Pomerance \cite[Lemma~3]{BP}, over $\C$. Suppose that no non-empty subsequence has
product $1$. Let $a_1,\dots,a_k\in\C^\times$, to be chosen, and expand
$\prod_{j}(a_j-s_j)=\sum_{h\in G}k_hh$ in the group ring $\C[G]$. The coefficient $k_1$ comes from the
subsets $I\subseteq\{1,\dots,k\}$ with $\prod_{i\in I}s_i=1$, so only from $I=\emptyset$, and
$k_1=a_1\cdots a_k\ne0$. Every character $\chi$ of $G$ extends to a ring homomorphism $\C[G]\to\C$, and
$\chi(\prod_j(a_j-s_j))=\prod_j(a_j-\chi(s_j))$. If the $a_j$ can be chosen so that every $\chi$ has
$\chi(s_j)=a_j$ for some $j$, then every $\chi$ vanishes on $\sum_hk_hh$, so by orthogonality
$k_1=|G|^{-1}\sum_\chi\chi(\sum_hk_hh)=0$, a contradiction.

The values $\chi(s_j)$ are $\lambda$-th roots of unity. Choose $a_1$ to be a value taken by $\chi(s_1)$
for at least a proportion $1/\lambda$ of all characters, remove those characters, choose $a_2$ in the same
way for the remaining characters and $s_2$, and so on (if no character remains, any
$a_j\in\C^\times$ will do). After $k$ steps at most
$|G|(1-1/\lambda)^k\le|G|\ee^{-k/\lambda}\le\ee^{-1}<1$ characters remain, that is, none.
\end{proof}

Alford, Granville and Pomerance prove the stronger bound with $\log(|G|/\lambda)$ in place of
$\log|G|$; they write that van Emde Boas and Kruyswijk and Meshulam each gave the result, and that their
own proof is a simplification of that of van Emde Boas and Kruyswijk \cite[p.~709]{AGP}.
Banks and Pomerance state their Lemma~3 as $D(G)<\lambda(G)(1+\log|G|)$, where $D(G)$ is the Davenport
constant; for the trivial group the right-hand side is $1=D(G)$, so the strict inequality fails there,
while Lemma~\ref{lem:dav} holds for every finite abelian group.

\begin{theorem}\label{thm:dav}
For an integer $L\ge1$ let $\lambda(L)$ be the exponent of $(\Z/L\Z)^\times$. Suppose that for every
$N$ there is $L\ge N$ with $\#P(3,L)>2\lambda(L)(1+\log\varphi(L))$. Then for every $N$ there is a rigid
Carmichael number of order three larger than $N$.
\end{theorem}

\begin{proof}
Let $N$ be given and take $L\ge N+1$ as in the hypothesis. The set $P(3,L)$ is finite (its elements
satisfy $p-1\mid L$), and its elements are prime to $L$. By Lemma~\ref{lem:dav} in $G=(\Z/L\Z)^\times$,
some non-empty $J\subseteq P(3,L)$ has $\prod J\equiv1\pmod L$. A single prime $p\in P(3,L)$ with
$p\equiv1\pmod L$ would have $p^2-1\mid L\mid p-1$, which is impossible; so $|J|\ge2$, and
$n:=\prod J\in C(3,L)$ is not prime. By Lemma~\ref{lem:howecon} it is a rigid Carmichael number of order
three, and $n\equiv1\pmod L$ with $n>1$ gives $n\ge L+1>N$.
\end{proof}

The proof uses the hypothesis with $\lambda(L)(1+\log\varphi(L))$ in place of
$2\lambda(L)(1+\log\varphi(L))$. We do not know any $L$ satisfying it. For $L$ built from a pool of primes
as in the proof of Theorem~\ref{thm:rigid}, $\lambda(L)$ is typically far larger than the pool. In the
proof of Alford, Granville and Pomerance, $\lambda(L)$ is kept small by building $L$ from primes $q$ with
$q-1$ smooth and then finding primes $p=dk+1$ with $d\mid L$; at order three one would need $dk+2$ and
$(dk+1)^2+(dk+1)+1$ to divide $L$ as well.

\section{Remarks on the hypotheses}\label{sec:hyp}

\subsection*{What is assumed}
Every hypothesis $\Sup$ of Theorems~\ref{thm:rigid}--\ref{thm:443} asks that, for some admissible
$(\sigma,\beta)$, at least $x^{1-\beta-o(1)}$ primes $p\in(x/2,x]$ in a residue class have $p^3-1$ (and,
in Theorems~\ref{thm:rigid}(b), \ref{thm:frob} and~\ref{thm:443}, $p+1$) free of prime factors larger
than $x^\sigma$, with $\sigma<\frac12$. The factor $p^2+p+1$ is of size about $x^2$, so its prime factors
must be below about its fourth root. We are not aware of any result that gives this, or the smoothness
of $p^2+p+1$ alone at prime arguments in this range; the results we know for linear shifts, such as
Lichtman's theorem below for $p-1$, do not reach quadratic factors. Our search was limited
(Section~\ref{ss:credit}).

\subsection*{Heuristics}
If $p-1$, $p+1$ and $p^2+p+1$ behaved like independent integers of sizes $x$, $x$ and $x^2$, a prime
$p\approx x$ would have $p^3-1$ free of prime factors above $x^\sigma$ with probability about
$\rho(1/\sigma)\rho(2/\sigma)$, and $(p+1)(p^3-1)$ with probability about $\rho(1/\sigma)^2\rho(2/\sigma)$,
where $\rho$ is Dickman's function; the residue classes would change only local factors. Then every
hypothesis $\Sup$ of this paper would hold with $\beta=0$ and every $\sigma>0$. This is a heuristic.
Nothing in it is proved, and the independence of the factorisations of $p-1$, $p+1$ and $p^2+p+1$ at
primes is precisely what no theorem we know controls. Howe's assumption at order three, in the range
of Corollary~\ref{cor:assumption}, is of the same kind: heuristically $v$ can be taken close to $u$
for every $u>2$, and then \eqref{eq:uv} holds.

\subsection*{Order one, and order two}
At $m=1$, $N^{(1)}_p=p-1$, and Lichtman \cite[Theorem~1.1]{Lic} proved that for every
$\sigma>15/(32\sqrt\ee)=0.2843\ldots$ there is $C$ with $\#\{x<p\le2x:\Pp(p-1)\le x^\sigma\}\gg
x/(\log x)^C$. This gives $\Sup(\text{all primes},N^{(1)};\sigma,0)$ for these $\sigma$, and
Theorem~\ref{thm:rigid}(a) at $m=1$ then gives, under GRH, at least $T^{1-\sigma-o(1)}$ Carmichael numbers
up to $T$ for every $\sigma\in(0.2843\ldots,\frac12)$. We record this only to show that the hypothesis of
Theorem~\ref{thm:rigid}(a) can be satisfied at $m=1$; it says nothing about $m\ge2$. Counts of size $T^{1-o(1)}$ for
ordinary Carmichael numbers have already been announced by others, as Shunia \cite[Section~1.3]{Shu} reports
(Kohlmeyer, Kruer, W.~Howe and Huffman, and Granville with Claude), so that the case $m=1$ is weaker than these;
we make no comparison of exponents. At $m=2$ the hypothesis asks for $p-1$ and $p+1$
jointly smooth; Shunia's Theorem~14.2 \cite{Shu} has a hypothesis of that kind for $p^2-1$.

\subsection*{The two conditions on $(\sigma,\beta)$}
The condition $\sigma<\frac12-\beta$ is used only to satisfy \eqref{eq:gaphyp} in Lemma~\ref{lem:gap}:
the GRH error $\sqrt x\log M$, with $\log M\approx x^\sigma$, must be smaller than the number $x^{1-\beta}$
of primes. The condition $\sigma<1-3\beta$ is used only for $2k\le|S|$ in Lemma~\ref{lem:subset}: the
gap $\gamma\approx x^{-\beta}$ forces subsets of size $k\approx x^{\sigma+2\beta}$ to beat $\log M\approx
x^\sigma$. For $\beta\le\frac14$ only the first condition matters, and the count exponent
$1-\sigma-3\beta$ is $\log(|S|/k)/\log x$ up to $o(1)$.

\section{Formal verification}\label{sec:formal}

The numbered statements of Sections~\ref{sec:intro}--\ref{sec:dav}, other than Lemma~\ref{lem:chernoff},
have been written in Lean~4 (version~4.33.1, with Mathlib), and their proofs have been accepted by the
verifier of the Prove2Me platform, and they also compile outside the platform (see below). Lemma~\ref{lem:grh} is a theorem of an earlier project on the
platform; the remarks are not formalised. The project on the platform consists of twenty
statements, namely Theorems~\ref{thm:rigid}(a), \ref{thm:rigid}(b), \ref{thm:frob}, \ref{thm:agr},
\ref{thm:443}, Corollary~\ref{cor:seven} and fourteen of the lemmas, propositions and theorems of
Sections~\ref{sec:howe}--\ref{sec:dav}, together with nineteen auxiliary theorems into which the longer
proofs are divided; seven of these auxiliary theorems are Lemmas~\ref{lem:subset}, \ref{lem:few},
\ref{lem:lift}, \ref{lem:colour}, \ref{lem:crt}, \ref{lem:interp} and Proposition~\ref{prop:engine}.
All thirty-nine are proved on the platform. The definitions reuse two earlier definition files of the
platform: Howe's notion of a Carmichael number of order $m$, stated by algebras exactly as above, and
the statement of GRH given in Section~\ref{sec:intro}. The project and its auxiliary theorems were made
public on the platform on 25 December 2026.

The formal statements were written from the hand proofs, compared with those proofs and with the
sources by model sessions that had not written them (see the disclosure below), and fixed on the platform before any proof was written;
the proofs changed none of them. The formal statements of the project and their proofs were written by the AI systems named
in the disclosure below, at the author's direction. The proofs also rest on Mathlib and on public theorems of
other projects of the platform, some of them written by others. For the project's own statements, this is a
machine check of the mathematics by systems that also wrote it, not a reading by other people.

GRH enters every formal statement that needs it as an explicit hypothesis, the statement of GRH of
Section~\ref{sec:intro}. A review by a model session that had written neither the statements nor the proofs
followed, for each of the four main statements of Theorems~\ref{thm:rigid}(b), \ref{thm:frob},
\ref{thm:443} and Corollary~\ref{cor:seven}, every platform theorem on which an accepted proof
depends, until none was left. The four closures together contain sixty-seven theorems (thirty-four of
this project and thirty-three public theorems of other projects), all proved. None of them is a formal
proof of GRH, or states GRH or a zero-free region without a hypothesis; the platform also hosts formal
proofs of GRH, by others, and the same procedure started from a theorem that uses one of them reaches it.
The closures of the four statements that lie outside those four (Proposition~\ref{prop:G},
Corollary~\ref{cor:assumption}, Lemma~\ref{lem:dav}, Theorem~\ref{thm:dav}) and of the other statements of the project
were followed in the same way, with the same outcome (seventy-two theorems in all). A search of the
source of the seventy-four accepted proofs in these closures, with comments removed, found no use of
\tn{sorry}, \tn{native\_decide}, \tn{axiom}, \tn{implemented\_by} or similar commands. That search is a
text search. In addition, the twenty theorems of the project have been compiled outside the platform,
with the standard Lean toolchain (version~4.33.1) and Mathlib, from an empty build directory and
together with every platform theorem and definition on which their accepted proofs depend. For each of
the twenty, and for the platform theorem used for Lemma~\ref{lem:grh}, Lean's \tn{\#print axioms} lists only
\tn{propext}, \tn{Classical.choice} and \tn{Quot.sound}. The project's page on the platform is \url{https://prove2.me/missions/53570d0b-622a-49b4-a8ea-d0f88e5e207d}. The Lean files of these statements and proofs, with every platform theorem and definition they rest on, are
in the public repository \url{https://github.com/vincentmele/math-proofs} (folders \texttt{lean/} and
\texttt{prove2me/higher-carmichael/}).

The formal proofs follow the proofs of this paper, with these differences. The formal proofs of
Lemmas~\ref{lem:prime} and~\ref{lem:gap} do not use Lemma~\ref{lem:grh}: they deduce what they need from
estimates for sums of characters over primes that were already on the platform, stated there with GRH
as a hypothesis, and the finite-group part of Lemma~\ref{lem:gap} was adapted from an accepted proof of a
related statement on the platform. Lemma~\ref{lem:colour} is proved by a deterministic weighted
pigeonhole argument, one index $\ell$ at a time, instead of by averaging over colourings.
Lemma~\ref{lem:subset} and Proposition~\ref{prop:G} are deduced from a counting theorem already on the
platform for subsets with product $1$ in a finite abelian group, which includes a Chernoff step, so
Lemma~\ref{lem:chernoff} is not used as such; in Proposition~\ref{prop:G} the size of the subset is
taken from the size condition of that theorem, as here. The bookkeeping of the exponents in the formal
proofs of Proposition~\ref{prop:engine} and Theorem~\ref{thm:rigid}(a) differs from ours in the
multiples of $\eps$, and the passage from all large $x$ to all large $T$ is Lemma~\ref{lem:interp} in
both. The formal proof of Corollary~\ref{cor:assumption} uses only the inequalities \eqref{eq:uvweak}, as
ours does. Theorem~\ref{thm:howe} is proved formally for every $m$ by a route of its own: it first finds
one exponent that serves for all $r\le m$ at once, by a Chinese remainder argument, and then compares
$x\mapsto x^n$ with a power of the Frobenius map on every $\F_p$-algebra spanned by at most $m$
elements; it does not follow Howe's reduction to local rings.

Table~\ref{tab:formal} gives the formal name of each numbered statement. ``Same'' means that the formal
statement says what the paper's statement says, with the conventions of Lean (natural numbers,
$\mathrm{L}_m$ written out, ``for all large $x$'' as an eventual statement on the real line, and counts as
cardinalities of finite sets). In Proposition~\ref{prop:engine} the function $f$ is defined on all natural
numbers, and its value at $0$ plays no role (the formal hypotheses force $f(0)=0$, and a given $f$ may be
redefined so at $0$); the formal condition (iii) is asked of every natural number with $\cC$, which one
obtains by replacing $\cC$ with ``$\cC$ and prime''. In Lemma~\ref{lem:gap} the formal statement asserts
some constant $C_1\ge1$, where the paper names $C_1=\max(48,16C_u)$.

\begin{table}[!htbp]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Formal name & Relation\\
\midrule
Theorem~\ref{thm:rigid}(a) & \tn{rigid\_count\_every\_order} & same\\
Theorem~\ref{thm:rigid}(b) & \tn{rigid\_order\_three\_count} & same\\
Theorem~\ref{thm:frob} & \tn{frobenius\_type\_count} & same\\
Theorem~\ref{thm:agr} & \tn{agrawal\_count\_every\_r} & same\\
Corollary~\ref{cor:seven} & \tn{agrawal\_seven\_count} & same\\
Theorem~\ref{thm:443} & \tn{frobenius\_type\_seven\_count} & same\\
Theorem~\ref{thm:howe} & \tn{howe\_theorem\_1} & same\\
Lemma~\ref{lem:howecon} & \tn{howe\_construction} & same\\
Proposition~\ref{prop:local} & \tn{local\_condition\_order\_three} & same\\
Lemma~\ref{lem:frobprop} & \tn{frobenius\_type\_properties} & same\\
Lemma~\ref{lem:frobcong} & \tn{frobenius\_congruence} & same\\
Proposition~\ref{prop:cubic} & \tn{counterexample\_of\_cubic\_class} & same\\
Lemma~\ref{lem:grh} & \tn{ABCarmichael.grh\_prime\_sum} & same; platform theorem\\
Lemma~\ref{lem:prime} & \tn{prime\_in\_class} & same\\
Lemma~\ref{lem:gap} & \tn{character\_gap} & same\\
Lemma~\ref{lem:chernoff} & --- & not formalised as stated\\
Lemma~\ref{lem:subset} & \tn{p210n\_fourier\_step} & same; auxiliary\\
Lemma~\ref{lem:few} & \tn{p210c\_few} & same; auxiliary\\
Lemma~\ref{lem:lift} & \tn{p210c\_lift} & same; auxiliary\\
Lemma~\ref{lem:colour} & \tn{p210c\_colour} & same; auxiliary\\
Lemma~\ref{lem:crt} & \tn{p210c\_crt} & same; auxiliary\\
Lemma~\ref{lem:cubic} & \tn{compatible\_subfamily\_cubic} & same\\
Lemma~\ref{lem:quartic} & \tn{compatible\_subfamily\_quartic} & same\\
Lemma~\ref{lem:interp} & \tn{p210n\_interp} & same; auxiliary\\
Proposition~\ref{prop:engine} & \tn{p210n\_root\_count} & same; auxiliary\\
Proposition~\ref{prop:G} & \tn{howe\_construction\_grh} & same\\
Corollary~\ref{cor:assumption} & \tn{howe\_assumption\_corollary} & same\\
Lemma~\ref{lem:dav} & \tn{davenport\_bound} & same\\
Theorem~\ref{thm:dav} & \tn{davenport\_form} & same\\
\bottomrule
\end{tabular}
\caption{The formal counterparts of the numbered statements. The names are in the namespace
\tn{HigherCarmichael}, except the one shown with another prefix, which belongs to an earlier public
project of the platform. Every formal theorem listed is proved on the platform. ``Auxiliary'' marks the seven of the nineteen
auxiliary theorems of the project that are statements of this paper.}\label{tab:formal}
\end{table}

\clearpage
\section*{AI assistance disclosure}

This work was carried out with Anthropic's Claude models, working as research agents under the
author's direction. The models proposed the arguments, wrote the proofs and the text, checked the
local claims and numerical constants of the proofs with PARI/GP, wrote the Lean formalisations
described in Section~\ref{sec:formal}, which were submitted to the Prove2Me platform at the author's
direction, and reviewed one another's work in separate sessions. The author set the questions,
directed the work and is responsible for the content. The proofs have been checked by independent
model sessions; they have not been refereed.


\begin{thebibliography}{99}

\bibitem{AKS} M.~Agrawal, N.~Kayal and N.~Saxena, \emph{PRIMES is in P}, Ann. of Math. (2)
\textbf{160} (2004), 781--793.

\bibitem{AGP} W.~R. Alford, A.~Granville and C.~Pomerance, \emph{There are infinitely many
Carmichael numbers}, Ann. of Math. (2) \textbf{139} (1994), 703--722.

\bibitem{Alp} L.~Alp\"oge, untitled remark announcing a proof of the Riemann hypothesis and of the
generalised Riemann hypothesis, formalised in Lean, 20 November 2026,
\url{https://alpo.ge/remark.pdf}; the Lean~4 sources are mirrored at
\url{https://github.com/leanprover-community/riemann-hypothesis} (the submission is commit
40e56ba), where the list of theorems proved includes the non-vanishing of $L(s,\chi)$ in the
half-plane to the right of the critical line for every Dirichlet character $\chi$ (the pole at
$s=1$ of a principal character excepted).

\bibitem{BP} W.~D. Banks and C.~Pomerance, \emph{On Carmichael numbers in arithmetic progressions},
J. Aust. Math. Soc. \textbf{88} (2010), 313--321.

\bibitem{How} E.~W. Howe, \emph{Higher-order Carmichael numbers}, Math. Comp. \textbf{69} (2000),
1711--1719; arXiv:math/9812089.

\bibitem{Lic} J.~D. Lichtman, \emph{Primes in arithmetic progressions to large moduli, and shifted
primes without large prime factors}, preprint, arXiv:2211.09641v1, 2022.

\bibitem{MD} R.~J. McIntosh and M.~Dipra, \emph{Carmichael numbers with $p+1\mid n+1$}, J. Number Theory
\textbf{147} (2015), 81--91.

\bibitem{MU} M.~Mitzenmacher and E.~Upfal, \emph{Probability and Computing: Randomized Algorithms
and Probabilistic Analysis}, Cambridge University Press, 2005.

\bibitem{Shu} J.~M. Shunia, \emph{Infinitely many Williams numbers}, preprint, arXiv:2612.38104v1,
23 December 2026.

\bibitem{Tit} E.~C. Titchmarsh, \emph{The Theory of Functions}, 2nd ed., Oxford University Press,
1939.

\bibitem{Wil} H.~C. Williams, \emph{On numbers analogous to the Carmichael numbers}, Canad. Math.
Bull. \textbf{20} (1977), 133--143.

\end{thebibliography}
\end{document}